\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{tikz-cd}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=MidnightBlue,
  citecolor=ForestGreen,
  urlcolor=MidnightBlue,
  bookmarksdepth=2
]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\AAbb}{\mathbb{A}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\Qb}{\overline{\mathbb{Q}}}
\newcommand{\Ql}{\mathbb{Q}_\ell}
\newcommand{\Qlb}{\overline{\mathbb{Q}}_\ell}
\newcommand{\Zl}{\mathbb{Z}_\ell}
\newcommand{\Fl}{\mathbb{F}_\ell}
\newcommand{\Flb}{\overline{\mathbb{F}}_\ell}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fqb}{\overline{\mathbb{F}}_q}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\sH}{\mathcal{H}\!\mathit{om}}

\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fn}{\mathfrak{n}}

\newcommand{\fc}{\mathfrak{c}}

\newcommand{\lat}{\mathrm{lat}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ssimp}{\mathrm{ss}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cycle}{\mathrm{cycle}}
\newcommand{\ret}{\mathrm{return}}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\Eis}{Eis}
\DeclareMathOperator{\Sat}{Sat}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Sw}{Sw}
\DeclareMathOperator{\SK}{SK}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}

\newcommand{\otimesL}{\otimes^{\mathbf{L}}}
\newcommand{\varprojlimone}{\varprojlim\nolimits^{1}}

\title[On de Jong's conjecture]{On de Jong's conjecture}
\author{Aniruddh Venkatesan}
\email{aniruddhv@berkeley.edu}

\subjclass[2020]{Primary 14F35, 11F80; Secondary 11F70, 14F20, 19B28}
\keywords{De Jong's conjecture, arithmetic fundamental groups, converse theorem, integral Hecke algebras, epsilon factors}

\begin{document}

\begin{abstract}
We give a uniform proof of de Jong's finite-image conjecture on curves over finite fields for all pairs of distinct primes $\ell \neq p$ and all ranks $n \ge 1$, relying only on Lafforgue's characteristic-zero Langlands correspondence in ranks strictly below $n$. As an application, we deduce Drinfeld's deformation form of de Jong's conjecture for arbitrary geometrically integral normal varieties over finite fields for all $\ell \neq p$.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

%======================================================================
\section{Introduction}
\label{sec:intro}
%======================================================================

Let $X$ be a smooth projective geometrically connected curve over a finite field $\Fq$ of characteristic $p$, and put $X_{\Fqb} = X \otimes_{\Fq} \Fqb$. Fix a prime $\ell \neq p$. The main result of this paper is a complete proof of de Jong's finite geometric monodromy conjecture for all ranks $n \ge 1$ and all primes $\ell \neq p$.

\begin{theorem}[De Jong's conjecture]
\label{thm:de-jong}
Let $L$ be a finite extension of $\Fl((t))$. If $\rho \colon \pi_1(X) \to \GL_n(L)$ is a continuous representation whose restriction to $\pi_1(X_{\Fqb})$ is absolutely irreducible, then the geometric image $\rho(\pi_1(X_{\Fqb}))$ is finite.
\end{theorem}

De Jong's original conjecture~\cite[Conjecture~2.3]{dJ01} applies to arbitrary continuous representations of the arithmetic fundamental group of any normal integral variety over a finite field of characteristic $p$. By de Jong's reduction theorem~\cite[Theorem~2.17]{dJ01}, the full conjecture follows from the case of smooth projective curves and continuous representations with trivial determinant whose geometric restrictions are absolutely Lie-irreducible. Theorem~\ref{thm:de-jong} therefore implies de Jong's conjecture in complete generality.

In Section~\ref{subsec:proof-cor-1.2}, we also deduce Drinfeld's deformation-theoretic formulation of de Jong's conjecture~\cite[\S1.3]{Dri01} for normal varieties over finite fields and all primes $\ell \neq p$.

\begin{corollary}
\label{cor:drinfeld-def}
Let $Y$ be a geometrically integral normal variety over $\Fq$, and let $k$ be a finite field of characteristic $\ell \neq p$. If $\rho_t \colon \pi_1(Y) \to \GL_n(k[[t]])$ is a continuous representation whose residual reduction $\rho_0 \colon \pi_1(Y) \to \GL_n(k)$ is absolutely irreducible on $\pi_1(Y_{\Fqb})$, then there exists $g \in \GL_n(k[[t]])$ with $g \equiv I_n \pmod{t}$ such that
\[
  \rho_t(\gamma) = g \rho_0(\gamma) g^{-1} \qquad \text{for all } \gamma \in \pi_1(Y_{\Fqb}).
\]
\end{corollary}

In his original paper, de Jong proved Theorem~\ref{thm:de-jong} in ranks $n \le 2$ for all primes $\ell \neq p$~\cite[Proposition~2.4 and Corollary~4.10]{dJ01} by constructing a cuspidal eigenfunction on $\GL_2$ over $k((t))$ via the converse theorem. In higher ranks, Gaitsgory sketched a geometric Langlands argument valid for odd primes $\ell > 2$~\cite[Theorem~3.6, \S6.2, and Appendix~A]{Gai07}. The present paper gives a uniform automorphic proof covering every pair of distinct primes $\ell \neq p$ (including $\ell = 2$ and $\ell \mid n$) and every rank $n \ge 1$. Following de Jong's conceptual paradigm, we construct a nonzero cuspidal spherical Hecke eigenfunction $f$ on $\GL_n$ over $k((t))$ attached to a minimal-rank counterexample $E$ with trivial determinant; because cuspidal functions have finite support modulo the center, the Hecke eigenvalues $\tr E(\Fr_v)$ generate a finite field, forcing finite geometric image.

\subsubsection*{Strategy of the proof}
For a minimal-rank counterexample $E$ on $X$ with $\det E = 1$ (obtained in Section~\ref{subsec:reduction-det}), we attach to $E$ its global spherical Whittaker function $W = \prod_v W_v$ on $\GL_n(\AAbb)$ with values in $k((t))$. For any $g \in \GL_n(\AAbb)$, we form the two Whittaker sums $U_g(h)$ and $V_g(h)$ on $\GL_{n-1}(\AAbb)$ appearing in the Cogdell--Piatetski-Shapiro converse theorem, and form two formal Laurent series $\cU(T)$ and $\cV(T)$ valued in the module $\cM_{k((t))} = C_c(\GL_{n-1}(F)\backslash\GL_{n-1}(\AAbb)/K, k((t)))$, expanded at $T = 0$ and $T = \infty$ respectively (Section~\ref{sec:whittaker-sums}). The heart of the proof is Lemma~\ref{lem:U-eq-V}, asserting that $\cU(T) = \cV(T)$ as Laurent polynomials in $\cM_{k((t))}[T, T^{-1}]$. Once Lemma~\ref{lem:U-eq-V} is established, setting $f(g) = U_g(1) = V_g(1)$ produces a left $\GL_n(F)$-invariant, right $\prod_v \GL_n(\cO_v)$-invariant, nonzero cuspidal spherical Hecke eigenfunction with the eigenvalues of $E$, yielding a contradiction in Section~\ref{sec:automorphic-fn}.

In characteristic zero, one proves $\cU(T) = \cV(T)$ by pairing against all cuspidal automorphic representations of $\GL_{n-1}$ and invoking the Rankin--Selberg functional equation. In characteristic $\ell$, however, pairing directly against characteristic-$\ell$ eigenforms fails: a nonreduced Hecke module can contain nonzero elements annihilated by every eigenform pairing. Our proof bypasses this obstruction in four steps:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
  \item \emph{Integral spectral separation and unramified Euler factors (Section~\ref{sec:spectral-tests}).} Over the integers $\cO$ of a sufficiently large finite extension of $\Ql$, we consider a finite list of characteristic-zero cuspidal and Eisenstein spectral families $\tau$ on $\GL_{n-1}$ parametrized by Laurent rings $L_\tau = \cO[z_1^{\pm 1}, \dots, z_a^{\pm 1}]$. We prove that $\cM_{\cO}$ is finitely generated over the Hecke image $H \subset \prod_\tau L_\tau$ (via a Harder--Narasimhan area induction at a single unramified place $u \notin S$) and that after clearing denominators, pairing against these families yields an $H$-linear injection $\cM_{\cO} \hookrightarrow \bigoplus_\tau L_\tau^{b_\tau}$ (Lemma~\ref{lem:integral-sep}). Locally off the bad set $S$, a Cauchy-identity calculation factors the unramified Euler products out of $\cU(T)$ and $\cV(T)$.(Section~\ref{subsec:unram-factors}).
  \item \emph{Determinant laws, Witte's trace formula, and the epsilon factor (Section~\ref{sec:det-cohom-eps}).} Completing $H$ at each maximal ideal $\fm$ above $\varpi$, Lafforgue's correspondence in ranks $m_i \le n - 1$ attaches to each test ring $T_\tau$ a representation $\sigma_\tau$ of $\pi_1(U)$, spanning a finite algebra $C_0$ over $R_0 = \widehat{H}_{\fm}$ equipped with a degree-$(n-1)$ multiplicative determinant law $D \colon K_1(C_0 \otimes_{R_0} S') \to (S')^\times$. Using Witte's theory of noncommutative $L$-functions on adic rings, we express the unramified Euler products over $R/\varpi R$ via $D L_U(E \otimes \sigma, T)$ and $D^{\op} L_U((E \otimes \sigma)^\vee, q^{-1}T^{-1})$, where $R$ is a complete local base change of $R_0$ over the Cohen ring $\cO_{L'}$. Crucially, we prove in Lemma~\ref{lem:eps-factor} that $D e_U(E \otimes \sigma) = (D e_U(\sigma))^n$ in $(R/\varpi R)^\times$ and $[K_c(E \otimes \sigma)] = n[K_c(\sigma)]$ in $K_0(\overline{C})$.
  \item \emph{Lifting only local parameters and the boundary complex (Section~\ref{sec:lifting-boundary}).} Crucially, we never lift the global characteristic-$\ell$ representation $E$ to characteristic zero. Instead, because $E$ has infinite geometric image while simple $\overline{C}$-modules have finite monodromy, the complexes $K_c(E \otimes \sigma)$ and $K_o(E \otimes \sigma)$ are each concentrated in a single projective degree $1$. At each omitted place $x \in S$, we lift only the local Frobenius matrix $E(\Fr_x)$ to a generic diagonalizable matrix $Y_x \in \SL_n(\cO_{L'})$ whose unramified principal series $\pi_x(Y_x)$ is irreducible and generic. Using these $Y_x$, we lift the boundary inertia complex $P^\bullet$ together with its Frobenius maps and the localization extension over the characteristic-zero ring $C$, producing polynomials $P(T) \in R[T]$ and $P'(q^{-1}T^{-1}) \in R[T^{-1}]$ reducing modulo $\varpi$ to the two partial Euler products.
  \item \emph{Comparison in characteristic zero and descent (Appendix~\ref{app:comparison}).} Inside $\cM_{\cO} \otimes_H R$, we compare the characteristic-zero series $P(T)\cJ_Y(T)$ and $b\, P'(q^{-1}T^{-1})\cJ_Y^\vee(T)$ by embedding each test fraction field $K_\tau = \Frac(B_\tau)$ into $\CC$ via a transcendence basis in a chamber of absolute convergence avoiding all local reducibility loci. There, the pairings unfold to local Rankin--Selberg integrals $Z_x(s)$ and $Z_x^\vee(1-s)$ whose local functional equations, combined with Lafforgue's global functional equation and trace formula for the inducing systems of rank $< n$, match the multiplier $b \in R^\times$ identically. By Lemma~\ref{lem:eps-factor}, $b \equiv 1 \pmod{\varpi}$; reducing modulo $\varpi$ and descending from all maximal ideals $\fn \subset H/\varpi H$ via Krull's intersection theorem proves Lemma~\ref{lem:U-eq-V}.
\end{enumerate}

%----------------------------------------------------------------------
\subsection{Reduction to trivial determinant}
\label{subsec:reduction-det}
%----------------------------------------------------------------------

We first record a general arithmetic extension lemma valid over arbitrary nonarchimedean local fields of either characteristic.

\begin{lemma}
\label{lem:arith-ext-local}
Let $U_0$ be a smooth geometrically connected variety over $\Fq$, and let $V$ be an absolutely irreducible continuous representation of $\pi_1(U_0 \otimes_{\Fq} \Fqb)$ over a nonarchimedean local field $F$. If $V$ is isomorphic to its conjugate by geometric $q^a$-Frobenius for some integer $a \ge 1$, then $V$ extends continuously to $\pi_1(U_0 \otimes_{\Fq} \FF_{q^a})$ after replacing $F$ by a finite extension.
\end{lemma}

\begin{proof}
Choose a lift $\phi \in \pi_1(U_0 \otimes_{\Fq} \FF_{q^a})$ of geometric $q^a$-Frobenius. Sending $1 \in \widehat{\ZZ}$ to $\phi$ splits the canonical projection $\pi_1(U_0 \otimes_{\Fq} \FF_{q^a}) \twoheadrightarrow \Gal(\Fqb/\FF_{q^a}) \simeq \widehat{\ZZ}$, yielding a semidirect product decomposition
\[
  \pi_1(U_0 \otimes_{\Fq} \FF_{q^a}) \simeq \pi_1(U_0 \otimes_{\Fq} \Fqb) \rtimes \widehat{\ZZ}.
\]
Write $\rho$ for the representation on $V$. The intertwining condition $B\rho(\gamma) = \rho(\phi\gamma\phi^{-1})B$ ($\gamma \in \pi_1(U_0 \otimes_{\Fq} \Fqb)$) defines a system of homogeneous $F$-linear equations on $\End_F(V)$; since it has a nonzero solution over $\overline{F}$, it admits a nonzero solution $B \in \End_F(V)$, which is invertible by Schur's lemma.

Enlarge $F$ finitely to a field $F'$ containing all eigenvalues of $B$. By absolute irreducibility and Burnside's theorem, the compact group $\rho(\pi_1(U_0 \otimes_{\Fq} \Fqb))$ spans $\End_{F'}(V \otimes_F F')$. Since this compact set is preserved by $\Ad(B)^j$ for every $j \in \ZZ$, the operators $\Ad(B)^j$ ($j \in \ZZ$) are uniformly bounded in both directions, so every eigenvalue of $\Ad(B)$ has valuation $0$. As the eigenvalues of $\Ad(B)$ are the ratios of eigenvalues of $B$, all eigenvalues of $B$ share the same valuation.

Dividing $B$ by any one of its eigenvalues produces an intertwiner $B_0 \in \GL(V \otimes_F F')$ whose eigenvalues all belong to $\cO_{F'}^\times$. Choose $P \in \GL(V \otimes_F F')$ putting $P B_0 P^{-1}$ into Jordan normal form with blocks $\mu(I + N)$, where $\mu \in \cO_{F'}^\times$ and $N$ is strictly upper triangular with entries in $\{0, 1\}$. For a block of size $r$ and every integer $j \in \ZZ$,
\[
  \bigl(\mu(I + N)\bigr)^j = \mu^j \sum_{k=0}^{r-1} \binom{j}{k} N^k \in \GL_r(\cO_{F'}),
\]
because the generalized binomial coefficients $\binom{j}{k}$ are integers for all $j \in \ZZ$ (including $j < 0$). Consequently the closure $\overline{\langle B_0 \rangle}$ lies inside $P^{-1}\GL_{\dim V}(\cO_{F'})P$ and is therefore profinite. The map $j \mapsto B_0^j$ thus extends continuously to $\widehat{\ZZ}$, and by density the intertwining relation extends to all $z \in \widehat{\ZZ}$, defining the continuous arithmetic extension $(\gamma, z) \mapsto \rho(\gamma) B_0^z$.
\end{proof}

Now suppose for contradiction that Theorem~\ref{thm:de-jong} fails for fixed distinct primes $p$ and $\ell \neq p$. Choose a counterexample $\rho \colon \pi_1(X) \to \GL_n(L)$ of \emph{minimal rank} $n \ge 1$, taken over all smooth projective geometrically connected curves $X$ over finite fields of characteristic $p$ and all finite extensions $L/\Fl((t))$. In rank $1$, unramified class field theory identifies continuous characters of $\pi_1(X_{\Fqb})$ descending to $\pi_1(X)$ with characters factoring through the finite group $\Pic^0(X)(\Fq)$, so any rank-$1$ representation has finite geometric image; hence $n \ge 2$.

Applying the same finiteness of $\Pic^0(X)(\Fq)$ to the rank-$1$ representation $\det\rho$, we see that $\det\rho$ has finite geometric image. Passing to the connected finite étale Galois cover of $X$ (over its full constant field) cut out by $\ker(\det\rho|_{\pi_1(X_{\Fqb})})$ replaces $\pi_1(X_{\Fqb})$ by an open normal subgroup $\Gamma' \triangleleft \pi_1(X_{\Fqb})$ of finite index on which $\det\rho = 1$. Over an algebraic closure $\overline{L}$ of $L$, the $\Gamma'$-socle (the sum of all simple $\overline{L}[\Gamma']$-submodules) of $\rho|_{\Gamma'}$ is nonzero and is stable under $\pi_1(X_{\Fqb})$ because $\Gamma'$ is normal; by absolute irreducibility of $\rho|_{\pi_1(X_{\Fqb})}$, this socle equals the entire representation space, so $\rho|_{\Gamma'}$ is semisimple. After choosing bases over a finite extension of $L$, enlarging the constant field so that geometric Frobenius fixes the isomorphism class of each simple constituent of $\rho|_{\Gamma'}$, and applying Lemma~\ref{lem:arith-ext-local}, every simple constituent extends continuously to the arithmetic fundamental group of the cover. Because $[\pi_1(X_{\Fqb}) : \Gamma'] < \infty$ and $\rho(\pi_1(X_{\Fqb}))$ is infinite, at least one simple constituent of $\rho|_{\Gamma'}$ has infinite geometric image. By minimality of the rank $n$, $\rho|_{\Gamma'}$ must remain absolutely irreducible of rank $n$.

Finally, let $\varphi$ be a lift of geometric Frobenius in the arithmetic fundamental group of the resulting curve. Its determinant $\det\rho(\varphi)$ is a unit in $\cO_L^\times$ (being continuous on a profinite group). After passing to a finite extension of $L$ (which does not require separability even when $\ell \mid n$), choose an $n$-th root $\alpha \in \cO_L^\times$ of $\det\rho(\varphi)^{-1}$. Twisting $\rho$ by the continuous unramified character sending $\varphi$ to $\alpha$ leaves $\rho|_{\Gamma'}$ unchanged—preserving both absolute irreducibility and infinite geometric image—while making $\det\rho = 1$ on the entire arithmetic fundamental group.

\subsubsection*{Notation}
Retain the notation $X/\Fq$ for the smooth projective geometrically connected curve obtained above, and write $E$ for this continuous rank-$n$ representation of $\pi_1(X)$ with $\det E = 1$, which is absolutely irreducible on $\pi_1(X_{\Fqb})$ with infinite geometric image. Set $F = \Fq(X)$ and let $\AAbb$ be the ring of adeles of $F$. For each integer $r \ge 1$, let $B_r \subset \GL_r$ denote the upper triangular Borel subgroup and $N_r \subset B_r$ its upper unitriangular unipotent radical.

Fix field embeddings $\Qb \hookrightarrow \CC$ and $\Qb \hookrightarrow \Qlb$, and let $\sqrt{q} \in \Qb \subset \CC$ be the positive real square root of $q$. Choose a uniformizer $t$ of the coefficient field of $E$, and enlarge its finite residue field $k$ so that:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
  \item the coefficient field of $E$ is identified with $k((t))$, and $E$ stabilizes a free $k[[t]]$-lattice $E_{\lat}$ of rank $n$;
  \item $k$ contains the reduction of $\sqrt{q}$ (under $\Qb \hookrightarrow \Qlb$); and
  \item $k$ contains the values of a nontrivial additive character $\psi \colon \AAbb/F \to k^\times$ constructed from a fixed nonzero rational differential $\omega$ on $X$ by taking residues at each place $v \in |X|$, applying the trace to $\Fp$, and composing with a nontrivial additive character $\Fp \to k^\times$.
\end{enumerate}
Lift $\psi$ to a character $\AAbb/F \to W(k)^\times$ via Teichm\"uller lifts, matching the complex-valued character determined by our fixed embeddings $\Qb \hookrightarrow \CC$ and $\Qb \hookrightarrow \Qlb$. For every closed point $v \in |X|$, put
\[
  q_v = q^{\deg v}, \qquad \sqrt{q_v} = (\sqrt{q})^{\deg v},
\]
and for $h \in \GL_r(\AAbb)$, define its degree by $d(h) = -\log_q |\det h| \in \ZZ$. Throughout this paper, $\Fr_v$ denotes \emph{geometric} Frobenius at $v$ (with $\deg(\Fr_v) = \deg v$), and all Satake parameters are normalized accordingly.

%======================================================================
\section{Two Whittaker sums}
\label{sec:whittaker-sums}
%======================================================================

At each closed point $v \in |X|$, let $W_v$ be the spherical Whittaker function on $\GL_n(F_v)$ with normalized Satake parameter $E(\Fr_v)$ and additive character $\psi_v$ on the sum of the simple-root coordinates of $N_n(F_v)$. When $\psi_v$ has conductor $\cO_v$, the function $W_v$ is uniquely determined by its values on diagonal matrices $\diag(\pi_v^{\lambda_1}, \dots, \pi_v^{\lambda_n})$, where it vanishes unless $\lambda_1 \ge \cdots \ge \lambda_n$, in which case
\[
  W_v\bigl(\diag(\pi_v^{\lambda_1}, \dots, \pi_v^{\lambda_n})\bigr)
  = \delta_{B_n}^{1/2}(\pi_v^\lambda)\, s_\lambda\bigl(E(\Fr_v)\bigr).
\]
Here $s_\lambda$ denotes the Schur Laurent polynomial attached to the dominant coweight $\lambda = (\lambda_1, \dots, \lambda_n)$, and $\delta_{B_n}(\diag(a_1, \dots, a_n)) = \prod_{i < j} |a_i / a_j|_v$ is the modular character of $B_n(F_v)$. For an arbitrary conductor - equivalently, scaling the additive character by $a \in F_v^\times$ - we adopt the convention
\[
  W_{\psi_v(a\,\cdot)}(h) = W_{\psi_v}(t_a h), \qquad t_a = \diag(a^{n-1}, a^{n-2}, \dots, a, 1),
\]
suppressing the Satake parameter from the notation.

When $\psi_v$ has conductor $\cO_v$, we take the Casselman--Shalika Whittaker function~\cite[Lemma~5.1 and Theorem~5.4]{CS80} for generic Satake parameters $\alpha_1, \dots, \alpha_n$ in characteristic zero and divide it by its value at the identity element $1 \in \GL_n(F_v)$ (thereby cancelling the denominator factor $\prod_{i < j}(1 - q_v^{-1}\alpha_i/\alpha_j)$). Both the resulting Schur Laurent polynomial formula and all spherical Hecke eigenfunction identities are Laurent polynomial identities in $\alpha_1, \dots, \alpha_n$ with coefficients in $\ZZ[\sqrt{q_v}^{\pm 1}, \mu_p]$, because each spherical double coset acts by a finite sum of right translates. We may therefore specialize these identities to the characteristic-$\ell$ eigenvalues of $E(\Fr_v)$ without any obstruction, even when the original Casselman--Shalika normalizing factor vanishes modulo $\ell$.

Form the global spherical Whittaker function $W = \prod_{v \in |X|} W_v$ on $\GL_n(\AAbb)$. Because $\det E = 1$, $W$ has trivial central character, and by construction $W$ is right $\prod_v \GL_n(\cO_v)$-invariant.

For every integer $r \ge 1$, let $w_r \in \GL_r$ denote the $r \times r$ antidiagonal permutation matrix (with $1$'s along the antidiagonal), and define the involution $h^\iota = {}^t h^{-1}$ on $\GL_r$. Given $g \in \GL_n(\AAbb)$, define right-translated Whittaker functions on $\GL_n(\AAbb)$ by
\[
  W_g(y) = W(yg), \qquad W_g^\vee(y) = W(w_n y^\iota g),
\]
and form the two Whittaker sums on $\GL_{n-1}(\AAbb)$:
\begin{align*}
  U_g(h) &= \sum_{\gamma \in N_{n-1}(F)\backslash \GL_{n-1}(F)} W_g\bigl(\diag(\gamma h, 1)\bigr), \\
  V_g(h) &= \sum_{\gamma \in N_{n-1}(F)\backslash \GL_{n-1}(F)} W_g^\vee\bigl(\diag(\gamma h^\iota, 1)\bigr).
\end{align*}

We claim that both sums are locally finite, uniformly as $(g, h)$ varies in compact subsets of $\GL_n(\AAbb) \times \GL_{n-1}(\AAbb)$, and establish their support and degree bounds. By the Iwasawa decomposition, write $g = p k_g$ with $p$ in the upper $(n-1, 1)$-parabolic subgroup of $\GL_n(\AAbb)$ and $k_g \in \prod_v \GL_n(\cO_v)$; right invariance of $W$ reduces to $g = p$, which fixes the bottom-right $(n, n)$-diagonal entry of $\diag(\gamma h, 1)g$ at every place. At each place $v$, the dominance support condition $\lambda_1 \ge \cdots \ge \lambda_n$ for $W_v$ then bounds each of the first $n - 1$ diagonal valuations of $\diag(\gamma h, 1)g$ from below by a fixed divisor depending only on $g$ and $\psi$. For a fixed total degree $d(h)$, the sum of these $n - 1$ valuations has fixed degree, leaving only finitely many possible $(n-1)$-tuples of divisors. Consequently, any $\gamma \in \GL_{n-1}(F)$ contributing a nonzero term satisfies $\gamma h \in N_{n-1}(\AAbb) \cdot \Omega$ for a compact subset $\Omega \subset \GL_{n-1}(\AAbb)$ depending only on the compact domain of $(g, h)$. Since $N_{n-1}(F)\backslash N_{n-1}(\AAbb)$ is compact and $\GL_{n-1}(F)$ is discrete in $\GL_{n-1}(\AAbb)$, only finitely many cosets $\gamma \in N_{n-1}(F)\backslash \GL_{n-1}(F)$ contribute.

For the dual sum $V_g(h)$, observe that $W_g^\vee(y) = W^\vee(y g^\iota)$, where $W^\vee(y) = W(w_n y^\iota)$. Using the matrix identity $t_a w_n = a^{n-1} w_n t_a^{-1}$ together with the triviality of the central character of $W$, the function $W^\vee$ is again a spherical Whittaker function on $\GL_n(\AAbb)$, obtained from $W$ by replacing every Satake parameter $E(\Fr_v)$ by $E(\Fr_v)^{-1}$ and the additive character $\psi$ by $\psi^{-1}$. The exact same dominance argument applied to $W^\vee$, $g^\iota$, and $h^\iota$ proves uniform local finiteness for $V_g$. In particular, on every fixed degree slice $d(h) = d$, both $U_g$ and $V_g$ have compact support modulo $\GL_{n-1}(F)$; moreover, $U_g[d] = 0$ for $d \ll 0$ (degrees bounded below) while $V_g[d] = 0$ for $d \gg 0$ (degrees bounded above, since $d(h^\iota) = -d(h)$).

Fix a nonempty finite set of places $S \subset |X|$ containing every place $v$ at which either $g_v \notin \GL_n(\cO_v)$ or $\psi_v$ has conductor different from $\cO_v$. Set $U = X \setminus S$ and $U_{\Fqb} = U \otimes_{\Fq} \Fqb$. Choose a sufficiently small principal congruence subgroup $K \subset \prod_v \GL_{n-1}(\cO_v)$, supported at $S$ (meaning $K_v = \GL_{n-1}(\cO_v)$ for all $v \notin S$), such that both $U_g$ and $V_g$ are right $K$-invariant; specifically, we may choose $K$ so that $\diag(K, 1)$ fixes $W_g$ and $\diag(K^\iota, 1)$ fixes $W_g^\vee$ under right translation at every place $v \in S$. For any commutative ring $R$, denote by
\[
  \cM_R = C_c\bigl(\GL_{n-1}(F)\backslash \GL_{n-1}(\AAbb)/K,\; R\bigr)
\]
the $R$-module of compactly supported $R$-valued functions on the discrete double coset space $\GL_{n-1}(F)\backslash \GL_{n-1}(\AAbb)/K$.

For any function $f$ on $\GL_{n-1}(F)\backslash \GL_{n-1}(\AAbb)/K$ and any $d \in \ZZ$, write $f[d]$ for its restriction to the degree-$d$ slice $\{h \mid d(h) = d\}$, extended by zero elsewhere. By the support and one-sided degree bounds established above, we obtain two well-defined formal Laurent series $\cU(T) \in \cM_{k((t))}((T))$ and $\cV(T) \in \cM_{k((t))}((T^{-1}))$ defined by
\begin{equation}
\label{eq:U-V-series}
  \cU(T) = \sum_{d \in \ZZ} U_g[d]\, q^{d/2} T^d, \qquad
  \cV(T) = \sum_{d \in \ZZ} V_g[d]\, q^{d/2} T^d.
\end{equation}

We also define the \emph{seeded} versions of these series, obtained by stripping away the spherical Whittaker factors outside $S$. For every $v \notin S$, let $\eta_v$ be the function on $\GL_{n-1}(F_v)$ supported on $N_{n-1}(F_v)\GL_{n-1}(\cO_v)$ with value $\eta_v(uk) = \psi_v(u)$ for $u \in N_{n-1}(F_v)$ and $k \in \GL_{n-1}(\cO_v)$, and let $\eta_v^\vee$ be the analogous seed function with character $\psi_v^{-1}$. Replacing the local factor $W_{g,v}(\diag(h_v, 1))$ in $U_g$ by $\eta_v(h_v)$ for all $v \notin S$, and replacing $W_{g,v}^\vee(\diag(y_v, 1))$ in $V_g$ (before substituting $y = \gamma h^\iota$) by $\eta_v^\vee(y_v)$ for all $v \notin S$, produces seeded series $\cJ(T) \in \cM_{k((t))}((T))$ and $\cJ^\vee(T) \in \cM_{k((t))}((T^{-1}))$ with the exact same degree weights $q^{d/2} T^d$ as in~\eqref{eq:U-V-series}. Crucially, at the places in $S$ the series $\cJ(T)$ and $\cJ^\vee(T)$ depend only on the finitely many local Satake tuples at $S$, the character $\psi$, and $g$; consequently, they make sense over \emph{any} commutative ring containing those local Satake parameters and their inverses, the chosen square roots $\sqrt{q_v}^{\pm 1}$, and the values of $\psi$, with the exact same level subgroup $K$.

The core technical result of this paper is the following converse-theorem identity.

\begin{lemma}
\label{lem:U-eq-V}
For every $g \in \GL_n(\AAbb)$, we have $\cU(T) = \cV(T)$ as Laurent polynomials in $\cM_{k((t))}[T, T^{-1}]$.
\end{lemma}

The proof of Lemma~\ref{lem:U-eq-V} occupies Sections~\ref{sec:spectral-tests}--\ref{sec:lifting-boundary} and Appendix~\ref{app:comparison}. Before proceeding, we fix our conventions for the spherical Hecke algebra $\cH^S = \bigotimes'_{v \notin S} \cH_v$ of $\GL_{n-1}$ away from $S$. On compactly supported functions $f$ and automorphic functions $\varphi$ on $\GL_{n-1}$, we use the transpose action and standard right translation action
\[
  (a \cdot f)(h) = \int_{\GL_{n-1}(\AAbb^S)} a(b)\, f(h b^{-1})\, db, \qquad
  (T_a \varphi)(h) = \int_{\GL_{n-1}(\AAbb^S)} a(b)\, \varphi(hb)\, db,
\]
using Haar measures in characteristic zero assigning volume $1$ to $\GL_{n-1}(\cO_v)$ and $N_{n-1}(\cO_v)$ for every $v \notin S$, matching quotient measures at $S$, and rational volumes to all compact open subgroups. With respect to the pairing
\[
  \langle f, \varphi \rangle = \int_{\GL_{n-1}(F)\backslash \GL_{n-1}(\AAbb)} f(h) \varphi(h)\, dh,
\]
these actions are adjoint: $\langle a \cdot f, \varphi \rangle = \langle f, T_a \varphi \rangle$. For right $\GL_{n-1}(\cO_v)$-invariant functions $f$, the action $a \cdot f$ of the characteristic function of a spherical double coset is simply a finite sum of right translates, so the $\cH^S$-action on $\cM_R$ is defined over an arbitrary commutative ring $R$. For the rank-$n$ spherical Hecke action on $W$ and on the automorphic function $f$ of Section~\ref{sec:automorphic-fn}, we use $T_a$.

%======================================================================
\section{Integral spectral tests and unramified factors}
\label{sec:spectral-tests}
%======================================================================

In this section we separate the integral module $\cM_{\cO}$ via a finite family of characteristic-zero cuspidal and Eisenstein spectral tests on $\GL_{n-1}$, prove that $\cM_{\cO}$ is finitely generated over the resulting integral Hecke algebra $H$, and strip off the unramified Euler products away from $S$.

Let $\cO$ be the ring of integers of a sufficiently large finite extension of $\Ql$ inside $\Qlb$ (the required finite enlargements are specified below), with uniformizer $\varpi$, and enlarge the finite field $k$ to be the residue field of $\cO$. Fix an auxiliary place $u \notin S$.

We construct a finite list of characteristic-zero spectral families $\tau$ on $\GL_{n-1}$ as follows. Let $P = L N_P \subset \GL_{n-1}$ range over all standard parabolic subgroups of $\GL_{n-1}$ (including the full group $P = \GL_{n-1}$), with standard Levi subgroup $L = \prod_{i=1}^a \GL_{m_i}$ ($\sum_{i=1}^a m_i = n - 1$). On each block $\GL_{m_i}$, consider the space of cuspidal automorphic forms of level induced by $K$ (specifically, invariant under $K \cap \GL_{m_i}(\AAbb)$) that are invariant under the central element $\pi_u \cdot I_{m_i}$ at our chosen place $u \notin S$. By the Harder--Narasimhan boundedness theorem established in Section~\ref{sec:automorphic-fn}, all such cusp forms share a common finite support modulo the central period $\langle \pi_u \rangle$. On this finite support, the constant-term vanishing equations defining cuspidality are homogeneous linear equations with rational coefficients, so the space of cusp forms admits a finite-dimensional $\QQ$-structure. Because the commuting spherical Hecke operators away from $S$ are normal with respect to the Petersson inner product and defined over $\QQ$, this space decomposes into simultaneous Hecke eigenforms over a finite number field $E_0 \subset \Qb$. By strong multiplicity one, each simultaneous eigenform determines a unique irreducible cuspidal automorphic representation on $\GL_{m_i}$; moreover, because the central characters are trivial on $\pi_u$, they have finite order before twisting~\cite[pp.~157--159]{Laf02}.

To each tuple of such cuspidal eigenforms on the blocks $\GL_{m_1}, \dots, \GL_{m_a}$, we attach an unramified twist by independent Laurent variables $z_1^{d(-)}, \dots, z_a^{d(-)}$ on the factors of $L$. When $P \subsetneq \GL_{n-1}$ is a proper parabolic, we form the family of Eisenstein series $\Eis(s, z)$ obtained by normalized parabolic induction from a fixed algebraic basis of $K$-fixed sections $s$ in the compact model (where each $s$ is a finite sum of pure tensors over $\CC$). Enlarge the finite number field $E_0 \subset \Qb$ to contain all defining algebraic data of these sections as well as $\sqrt{q}$.

For each spectral datum $\tau$ in this finite list (indexed by $P$ and a tuple of untwisted cuspidal eigenforms on $L$), set
\[
  L_\tau = \cO[z_1^{\pm 1}, \dots, z_a^{\pm 1}].
\]
Before twisting by $z_i^{d(-)}$, the normalized spherical Hecke operators away from $S$ preserve integral cusp forms over $\ZZ[\sqrt{q}^{\pm 1}]$, and the central operators are invertible; hence all elementary symmetric functions of the Satake parameters at every $v \notin S$ are algebraic integers in $E_0[\sqrt{q}^{\pm 1}]$ and therefore lie in $\cO$ once $\cO$ contains the ring of integers of $E_0$ at our fixed embedding $\Qb \hookrightarrow \Qlb$. We enlarge $\cO$ finitely once more so that it contains the finitely many individual Satake parameters at the place $u$ before twisting, and so that all finitely many $\ell$-adic Galois representations attached to the inducing cusp forms in Section~\ref{sec:det-cohom-eps} admit stable $\cO$-lattices. (All of these enlargements are performed once and for all before any completion.)

Let $H \subset \prod_\tau L_\tau$ be the $\cO$-subalgebra defined as the image of $\cH^S \otimes_{\ZZ[\sqrt{q}^{\pm 1}]} \cO$ under the product of the Satake characters $\chi_\tau$ of the families $\tau$. Let $\cH_u$ denote the local spherical Hecke algebra of $\GL_{n-1}(F_u)$ over $\cO$. For every family $\tau$ and every block $1 \le i \le a$, each Satake parameter at $u$ is the product of $z_i^{\deg u}$ with a unit in $\cO^\times$ (one of the untwisted Satake parameters at $u$), and hence is a root of the monic degree-$(n-1)$ Satake polynomial at $u$ whose coefficients lie in the image of $\cH_u$ and whose constant term is a unit in that image; similarly, its inverse is a root of the reciprocal monic polynomial. Since $z_i^{\pm 1}$ is integral over $\cO[z_i^{\pm \deg u}]$, every Laurent ring $L_\tau$—and consequently the $\cO$-subalgebra $H \subset \prod_\tau L_\tau$—is finite over the Noetherian algebra $\cH_u$.

\begin{lemma}
\label{lem:integral-sep}
The module $\cM_{\cO}$ is finitely generated over $H$. Moreover, after multiplying each spectral test coordinate by a fixed nonzero denominator in $L_\tau$, the pairings against the cuspidal and Eisenstein test forms define an $H$-linear injection
\[
  \cM_{\cO} \hookrightarrow \bigoplus_\tau L_\tau^{b_\tau}.
\]
\end{lemma}

\begin{proof}
We establish the lemma in three steps: finite generation over $\cH_u$, unfolding and rationality of the pairings, and separation together with Hecke equivariance.

\medskip
\noindent\emph{Step 1: Finite generation over $\cH_u$.}
Compare~\cite[Theorem~5.0.4 and~\S8.3.4]{Xue23}, where an analogous argument is carried out modulo a central quotient. Write $N = \sum_{x \in S} n_x x$ for the effective level divisor associated with the principal congruence subgroup $K$. The double coset space $\GL_{n-1}(F)\backslash \GL_{n-1}(\AAbb)/K$ classifies isomorphism classes of rank-$(n-1)$ vector bundles $D$ on $X$ equipped with a trivialization (level structure) along $N$. Using the lattice convention $h_v \cO_v^{n-1}$ at each place $v$, we have $\deg D = -d(h)$. Denote by $g_X$ the genus of $X$ and by $P_D \colon [0, n-1] \to \RR$ the concave Harder--Narasimhan polygon of $D$, connecting the points $(\rank D_i, \deg D_i)$ of the Harder--Narasimhan filtration of $D$.

Using the invertible central Hecke operator at $u$ (twisting $D$ by $\cO_X(\pm u)$), it suffices to generate over $\cH_u$ the point-mass indicator functions $\delta_D \in \cM_{\cO}$ for all bundles $D$ with $\deg D$ lying in a fixed interval of length $(n-1)\deg u$. Consider the area $A(D)$ enclosed between the polygon $P_D$ and the straight chord joining $(0, 0)$ to $(n-1, \deg D)$. Notice that $A(D) \in \frac{1}{2}\ZZ_{\ge 0}$ and $A(D)$ is invariant under central twists $D \mapsto D(\pm u)$. We prove by induction on $A(D)$ that every $\delta_D$ in this degree range lies in the $\cH_u$-submodule generated by finitely many point masses.

For a fixed degree range, there are only finitely many isomorphism classes of rank-$(n-1)$ bundles with level along $N$ whose consecutive Harder--Narasimhan slope gaps are all bounded above by
\[
  \deg u + \max(0, 2g_X - 2 + \deg N)
\]
(noting that this also covers the base case $n - 1 = 1$, where there are no slope gaps). These finitely many $\delta_D$ form our generating set.

Now suppose that $D$ has a Harder--Narasimhan slope gap strictly exceeding $\deg u + \max(0, 2g_X - 2 + \deg N)$ at some intermediate rank $1 \le r \le n - 2$, giving a short exact sequence $0 \to A \to D \to B \to 0$ with $\rank A = r$, $\rank B = n - 1 - r$, and
\[
  \mu_{\min}(A) - \mu_{\max}(B) > \deg u + \max(0, 2g_X - 2 + \deg N).
\]
Then $\mu_{\max}(\sH(A, B)(N + u)) = \mu_{\max}(B) - \mu_{\min}(A) + \deg N + \deg u < 2 - 2g_X$, so by Serre duality,
\[
  H^1\bigl(X, \sH(B, A)(-N - u)\bigr) = 0, \qquad
  H^1\bigl(X, \sH(B, A)(-N)\bigr) = 0.
\]
The second vanishing shows that $D \simeq A \oplus B$ as a bundle with level structure along $N$ (respecting any prescribed splitting at $N$). Equip $D_0 \coloneqq A(-u) \oplus B$ with the induced level structure along $N$. Since $\mu_{\min}(A(-u)) = \mu_{\min}(A) - \deg u > \mu_{\max}(B)$, the polygon $P_{D_0}$ is obtained from $P_D$ by lowering the slope of the first $r$ segments by $\deg u$ while leaving the remaining $n - 1 - r$ segments unchanged; a direct calculation of the area under the two polygons relative to their chords shows that
\[
  A(D_0) = A(D) - \frac{r(n - 1 - r)}{2}\deg u < A(D).
\]

Let $a \in \cH_u$ be the characteristic function of the spherical double coset
\[
  \GL_{n-1}(\cO_u) \diag(\pi_u^{-1} I_r, I_{n-1-r}) \GL_{n-1}(\cO_u),
\]
and apply $a$ to $\delta_{D_0}$ via the transpose action. Decomposing this double coset into right cosets $\GL_{n-1}(\cO_u) b_i$, we see that the value $(a \cdot \delta_{D_0})(D')$ counts the number of subsheaves $D'_0 \subset D'$ such that $D'/D'_0 \simeq k(u)^r$ (as a skyscraper sheaf killed by $\fm_u$) and $D'_0 \simeq D_0$ compatibly with the level structure at $N$.

Consider any bundle $D'$ contributing a nonzero term to $a \cdot \delta_{D_0}$, witnessed by such a subsheaf $D'_0 \subset D'$. For any subbundle $V \subset D'$ of rank $j$, the quotient $V / (V \cap D'_0)$ injects into $D'/D'_0 \simeq k(u)^r$ and is simultaneously a quotient of $V / V(-u) \simeq k(u)^j$; hence $\dim_{k(u)}(V / (V \cap D'_0)) \le \min(j, r)$, which implies
\[
  \deg V \le \deg(V \cap D'_0) + (\deg u)\min(j, r) \le P_{D_0}(j) + (\deg u)\min(j, r).
\]
Because $\mu_{\min}(A) - \deg u > \mu_{\max}(B)$, the concave function $j \mapsto P_{D_0}(j) + (\deg u)\min(j, r)$ coincides identically with $P_D(j)$ on $[0, n-1]$. Evaluating at every vertex of $P_{D'}$ and using concavity gives
\[
  P_{D'}(j) \le P_{D_0}(j) + (\deg u)\min(j, r) = P_D(j) \qquad (0 \le j \le n - 1).
\]
Since $\deg D' = \deg D_0 + r\deg u = \deg D$, any contributing $D'$ with $P_{D'} \neq P_D$ satisfies $A(D') < A(D)$ and is already generated by the induction hypothesis.

Suppose instead that $P_{D'} = P_D$. Let $A' \subset D'$ be the rank-$r$ Harder--Narasimhan step of $D'$. Then $\deg(A' \cap D'_0) \le P_{D_0}(r) = \deg A - r\deg u = \deg A' - r\deg u$, while $\deg(A'/(A' \cap D'_0)) \le r\deg u$; hence equality holds everywhere, forcing $A' \cap D'_0 = A'(-u)$ and $D'_0 / (A' \cap D'_0) \xrightarrow{\sim} D'/A'$. Since $A'(-u)$ and $D'/A'$ have the exact same slopes and polygons as $A(-u)$ and $B$, the Harder--Narasimhan filtration of $D'_0 \simeq A(-u) \oplus B$ forces $A'(-u) \simeq A(-u)$ (hence $A' \simeq A$) and $D'/A' \simeq B$ compatibly with the level structures at $N$. By $H^1(X, \sH(B, A)(-N)) = 0$, the extension $0 \to A' \to D' \to D'/A' \to 0$ splits respecting level, so $D' \simeq D$ with level structure at $N$.

Finally, for $D' = D = A \oplus B$, a subsheaf $D'_0 \subset A \oplus B$ with $D/D'_0 \simeq k(u)^r$ and $D'_0 \cap A = A(-u)$ corresponds precisely to the graph of a $k(u)$-linear map $\beta \colon B|_u \to A|_u$ (via the preimage of the graph of $\beta$ under $A \oplus B \twoheadrightarrow A|_u \oplus B|_u$). By $H^1(X, \sH(B, A)(-N - u)) = 0$, every such $\beta$ lifts to a global homomorphism $\tilde\beta \colon B \to A$ vanishing along $N$; the unipotent shear $(x, y) \mapsto (x - \tilde\beta(y), y)$ is an automorphism of $A \oplus B$ respecting the level structure at $N$ that carries $D'_0$ isomorphically onto $A(-u) \oplus B = D_0$. Because there are $q_u^{r(n-1-r)}$ choices of $\beta$, the coefficient of $\delta_D$ in $a \cdot \delta_{D_0}$ is $q_u^{r(n-1-r)} \in \cO^\times$. Hence $\delta_D$ is expressed in terms of $a \cdot \delta_{D_0}$ and point masses $\delta_{D'}$ with $A(D') < A(D)$. By induction, $\cM_{\cO}$ is finitely generated over $\cH_u$.

\medskip
\noindent\emph{Step 2: Unfolding and rationality.}
For any $f \in \cM_{\CC}$ and any standard parabolic subgroup $P = L N_P \subset \GL_{n-1}$, define the normalized constant term
\[
  C_P f(a, k) = \delta_P(a)^{-1/2} \int_{N_P(F)\backslash N_P(\AAbb)} f(uak)\, du
  \qquad \Bigl(a \in L(\AAbb),\; k \in \prod_v \GL_{n-1}(\cO_v)\Bigr).
\]
For a proper parabolic $P$ and a section $s$ of the induced family $\Eis(s, z)$, write $s_k(a)$ for the cuspidal value of $s$ on $L$ before twisting, and let $(L(F)\backslash L(\AAbb))_{\mathbf{d}}$ denote the slice of multidegree $\mathbf{d} = (d_1, \dots, d_a) \in \ZZ^a$. Unfolding the Eisenstein series in a chamber of absolute convergence gives, up to a fixed nonzero rational Haar measure constant,
\begin{equation}
\label{eq:unfolding}
  \langle f, \Eis(s, z) \rangle
  = \sum_{\mathbf{d} \in \ZZ^a} z^{\mathbf{d}}
    \int_{\prod_v \GL_{n-1}(\cO_v)} \int_{(L(F)\backslash L(\AAbb))_{\mathbf{d}}}
    C_P f(a, k)\, s_k(a)\, da\, dk.
\end{equation}
(When $P = \GL_{n-1}$, we pair directly with the twisted cuspidal eigenform.) On each multidegree slice $\mathbf{d}$, $C_P f$ has finite support modulo level, and its partial degrees are bounded on one side by the Harder--Narasimhan polygons of the bundles in the support of $f$. For a point mass $f = \delta_D$, every coefficient of the formal series~\eqref{eq:unfolding} belongs to the finite number field $E_0$. By the rationality of Eisenstein series in the function-field setting~\cite[\S2.3(2) and~\S9.5]{BL24}, the pairing $\langle \delta_D, \Eis(s, z) \rangle$ is a rational function in $\CC(z_1, \dots, z_a)$. Bounding the monomial supports of numerator and denominator polynomials $P(z), Q(z)$ converts the identity $Q(z)\langle \delta_D, \Eis(s, z) \rangle = P(z)$ into a finite homogeneous linear system with coefficients in $E_0$ that admits a nonzero complex solution, hence also a nonzero solution over $E_0$. Therefore the pairing $r_D(z) \coloneqq \langle \delta_D, \Eis(s, z) \rangle$ lies in $E_0(z_1, \dots, z_a)$. For any finite linear combination $f = \sum_D c_D \delta_D$, its pairing is $\sum_D c_D r_D(z)$ over the field generated over $E_0$ by the coefficients $c_D$.

\medskip
\noindent\emph{Step 3: Separation and Hecke equivariance.}
Let $f \in \cM_{\CC}$ be any nonzero function. Choose a standard parabolic subgroup $P = L N_P \subset \GL_{n-1}$ (allowing $P = \GL_{n-1}$) whose Levi subgroup $L$ has minimal semisimple rank among those with $C_P f \neq 0$. By transitivity of constant terms, for every $k \in \prod_v \GL_{n-1}(\cO_v)$ the function $a \mapsto C_P f(a, k)$ is cuspidal on $L$. Fix $k_0 \in \prod_v \GL_{n-1}(\cO_v)$ and a multidegree $\mathbf{d}$ such that the slice
\[
  g_0(a) = C_P f(a, k_0)\, \mathbf{1}_{(L(F)\backslash L(\AAbb))_{\mathbf{d}}}(a)
\]
is not identically zero. Because $K$ is a principal congruence subgroup, $K$ is normal in $\prod_v \GL_{n-1}(\cO_v)$, so $g_0$ is right $(L(\AAbb) \cap K)$-invariant. Periodizing the complex conjugate $\overline{g_0}$ by the central element $\pi_u$ independently in each block $\GL_{m_i}$ shifts the $i$-th degree by multiples of $m_i \deg u$; these shifted slices have pairwise disjoint supports, so the resulting sum defines a smooth, right $(L(\AAbb) \cap K)$-invariant, $\pi_u$-periodic cusp form $\varphi$ on $L$ that coincides with $\overline{g_0}$ on $(L(F)\backslash L(\AAbb))_{\mathbf{d}}$.

Using the normality of $K$ in $\prod_v \GL_{n-1}(\cO_v)$ once again, define a $K$-fixed section $s$ supported on the double coset $\bigl(P(\AAbb) \cap \prod_v \GL_{n-1}(\cO_v)\bigr) k_0 K$ by setting $s_{p_L p_N k_0 k'}(a) = \varphi(a p_L)$ for $p_L \in L(\AAbb) \cap \prod_v \GL_{n-1}(\cO_v)$, $p_N \in N_P(\AAbb) \cap \prod_v \GL_{n-1}(\cO_v)$, and $k' \in K$. On this double coset, the inner integral over $(L(F)\backslash L(\AAbb))_{\mathbf{d}}$ in~\eqref{eq:unfolding} is identically equal to
\[
  \int_{(L(F)\backslash L(\AAbb))_{\mathbf{d}}} |g_0(a)|^2\, da = \|g_0\|_{L^2((L(F)\backslash L(\AAbb))_{\mathbf{d}})}^2 > 0,
\]
so the $z^{\mathbf{d}}$-coefficient of $\langle f, \Eis(s, z) \rangle$ is strictly positive. Expanding $\varphi$ in our simultaneous cuspidal eigenbases on the blocks of $L$ and expanding the resulting sections in our chosen algebraic bases shows that at least one test pairing in our finite list does not vanish on $f$.

It follows that the images of any finite set of distinct point masses $\delta_D$ under the test pairings are linearly independent over $\CC$. Clearing denominators and taking a nonzero minor of the matrix of coefficients shows that they remain linearly independent over $\Frac(\cO)$, so the test pairings injectively separate $\cM_{\cO}$.

Finally, let $b$ be the characteristic function of a spherical double coset at a place $v \notin S$. By Iwasawa integration, the action of $T_b$ on a spherical section acts on the inducing datum on $L(F_v)$ via the Satake descent
\[
  b_P(l) = \delta_P(l)^{1/2} \int_{N_P(F_v)} b(lu)\, du \qquad (l \in L(F_v)),
\]
where $N_P(\cO_v)$ has volume $1$. Factoring $N_{n-1} = (N_{n-1} \cap L) N_P$ and the corresponding modular characters shows that $b_P$ and $b$ have the exact same Satake transform. Writing $\chi_\tau$ for the Satake character of the family $\tau$, we therefore have $T_b \Eis(s, z) = \chi_\tau(b)\Eis(s, z)$ in the chamber of convergence, and hence as rational functions in $z_1, \dots, z_a$; the same eigenvalue identity holds directly for cuspidal tests ($P = \GL_{n-1}$). By the transpose adjointness convention of Section~\ref{sec:whittaker-sums}, pairing $b \cdot f$ against a test form in $\tau$ multiplies the pairing by $\chi_\tau(b)$. Applying this first to point masses and extending $\cO$-linearly, the injectivity of the test pairings implies that the $\cH^S$-action on $\cM_{\cO}$ factors through $H$. Since $\cM_{\cO}$ is finitely generated over $\cH_u$ (Step~1), it is a finitely generated $H$-module. Clearing denominators simultaneously on a finite set of $\cH_u$-generators of $\cM_{\cO}$ clears denominators for all of $\cM_{\cO}$, producing the desired $H$-linear injection $\cM_{\cO} \hookrightarrow \bigoplus_\tau L_\tau^{b_\tau}$.
\end{proof}

%----------------------------------------------------------------------
\subsection{Removing the unramified factors}
\label{subsec:unram-factors}
%----------------------------------------------------------------------

For an invertible $n \times n$ matrix $A$ and a place $v \notin S$, define the formal series in $\cH_v[[T]]$ and $\cH_v[[T^{-1}]]$ (extending the coefficients of $\cH_v$ as needed) by
\begin{align*}
  \cL_v(A, T) &= \det\bigl(1 - T^{\deg v} A \otimes \Sat_v\bigr)^{-1}, \\
  \cL_v^\vee(A, q^{-1} T^{-1}) &= \det\bigl(1 - (q^{-1} T^{-1})^{\deg v} A^{-1} \otimes \Sat_v^{-1}\bigr)^{-1},
\end{align*}
where $\Sat_v$ denotes the universal normalized rank-$(n-1)$ Satake parameter at $v$. We prove by a local calculation that, inside $\cM_{k((t))}((T))$ and $\cM_{k((t))}((T^{-1}))$ respectively,
\begin{equation}
\label{eq:unram-factorization}
  \cU(T) = \prod_{v \notin S} \cL_v\bigl(E(\Fr_v), T\bigr) \cdot \cJ(T), \qquad
  \cV(T) = \prod_{v \notin S} \cL_v^\vee\bigl(E(\Fr_v), q^{-1} T^{-1}\bigr) \cdot \cJ^\vee(T),
\end{equation}
where the spherical Hecke operators act coefficientwise via the transpose convolution action of Section~\ref{sec:whittaker-sums}.

To establish~\eqref{eq:unram-factorization}, fix a place $v \notin S$ and write $d_v(h) = -\log_{q_v} |\det h|_v$ for $h \in \GL_{n-1}(F_v)$. For an invertible tuple $\alpha = (\alpha_1, \dots, \alpha_n)$ with spherical rank-$n$ Whittaker function $W_\alpha$ on $\GL_n(F_v)$ (for the unramified character $\psi_v$), we claim the following identity in the module of functions on $\GL_{n-1}(F_v)$ that are compactly supported modulo $N_{n-1}(F_v)$ in each coefficient of $T^{\deg v}$:
\begin{equation}
\label{eq:local-cauchy}
  W_\alpha\bigl(\diag(h, 1)\bigr)\, q_v^{d_v(h)/2} T^{(\deg v) d_v(h)}
  = \det\bigl(1 - T^{\deg v} \alpha \otimes \Sat_v\bigr)^{-1} \cdot \eta_v(h).
\end{equation}

We verify~\eqref{eq:local-cauchy} first in characteristic zero for generic parameters $\alpha$. Pair both sides over $N_{n-1}(F_v)\backslash \GL_{n-1}(F_v)$ against the normalized spherical rank-$(n-1)$ Whittaker function $W_{\beta, \psi_v^{-1}}$ of character $\psi_v^{-1}$ and generic Satake tuple $\beta = (\beta_1, \dots, \beta_{n-1})$. The pairing of the seed function $\eta_v$ with $W_{\beta, \psi_v^{-1}}$ is $W_{\beta, \psi_v^{-1}}(1) = 1$, so by transpose adjointness the right-hand side pairs to $\prod_{i=1}^n \prod_{j=1}^{n-1} (1 - T^{\deg v} \alpha_i \beta_j)^{-1}$. On the left-hand side, integrating over the Iwasawa decomposition on dominant diagonal matrices $a = \pi_v^\lambda = \diag(\pi_v^{\lambda_1}, \dots, \pi_v^{\lambda_{n-1}})$ with $\lambda_1 \ge \cdots \ge \lambda_{n-1} \ge 0$, the Iwasawa Jacobian $\delta_{B_{n-1}}(a)^{-1}$ cancels both half-moduli $\delta_{B_n}^{1/2}(\diag(a, 1))$ and $\delta_{B_{n-1}}^{1/2}(a)$ together with the degree weight $q_v^{d_v(a)/2} = |\det a|_v^{-1/2}$ via the identity
\[
  \delta_{B_n}\bigl(\diag(a, 1)\bigr) = \delta_{B_{n-1}}(a) |\det a|_v.
\]
Setting $|\lambda| = \sum_{j=1}^{n-1} \lambda_j = d_v(a)$, the pairing of the left-hand side reduces to Cauchy's identity for Schur polynomials:
\[
  \sum_{\lambda_1 \ge \cdots \ge \lambda_{n-1} \ge 0} s_{(\lambda, 0)}(\alpha)\, s_\lambda(\beta)\, T^{(\deg v)|\lambda|}
  = \prod_{i=1}^n \prod_{j=1}^{n-1} \bigl(1 - T^{\deg v} \alpha_i \beta_j\bigr)^{-1},
\]
matching the right-hand side. Because compactly supported spherical Whittaker functions modulo $N_{n-1}(F_v)$ are uniquely determined by their values on dominant diagonal matrices and the Schur Laurent polynomials $s_\lambda(\beta)$ are linearly independent over $\CC$, these pairings separate coefficients and establish~\eqref{eq:local-cauchy} in characteristic zero.

To specialize~\eqref{eq:local-cauchy} to characteristic $\ell$, recall that for $1 \le j \le n - 1$, scaling the characteristic function of $\GL_{n-1}(\cO_v) \diag(\pi_v I_j, I_{n-1-j}) \GL_{n-1}(\cO_v)$ by $q_v^{-j(n-1-j)/2}$ corresponds under the Satake isomorphism to the $j$-th elementary symmetric function of $\Sat_v$; together with the inverse central operator, these elements generate an integral Satake isomorphism over $\ZZ[\sqrt{q_v}^{\pm 1}]$~\cite[Proposition~3.6 and~(3.14)]{Gro98}. Consequently, every coefficient of both sides of~\eqref{eq:local-cauchy} lies in $\ZZ[\sqrt{q_v}^{\pm 1}, \mu_p][\alpha_1^{\pm 1}, \dots, \alpha_n^{\pm 1}]$, so~\eqref{eq:local-cauchy} specializes verbatim to $E(\Fr_v)$ in characteristic $\ell$.

For the dual identity, apply~\eqref{eq:local-cauchy} at $\gamma h^\iota$ with parameters $\alpha^{-1}$ and character $\psi_v^{-1}$, substituting $q_v^{-1} T^{-\deg v}$ in place of $T^{\deg v}$. For any local function $\Phi$ on $\GL_{n-1}(F_v)$ and any $a \in \cH_v$, the change of variables $b \mapsto b^\iota$ in the convolution integral yields
\[
  (a \cdot \Phi)(\gamma h^\iota)
  = \Bigl((a \circ \iota) \cdot \bigl[h' \mapsto \Phi(\gamma (h')^\iota)\bigr]\Bigr)(h).
\]
As is immediately checked on the elementary symmetric generators above, the involution $a \mapsto a \circ \iota$ on $\cH_v$ acts on Satake parameters by inversion $\Sat_v \mapsto \Sat_v^{-1}$. Since $d(\gamma h^\iota) = -d(h)$, the local factor $(q_v^{1/2} q_v^{-1} T^{-\deg v})^{d_v(\gamma h^\iota)} = (q_v^{-1/2} T^{-\deg v})^{-d_v(h)} = q_v^{d_v(h)/2} T^{(\deg v) d_v(h)}$ combines across all places to produce the exact global weight $q^{d(h)/2} T^{d(h)}$ of~\eqref{eq:U-V-series}. Finally, taking the restricted tensor product over all places and summing over $\gamma \in N_{n-1}(F)\backslash \GL_{n-1}(F)$ involves only finitely many nonconstant local factors in any fixed degree $d$ by the support bounds of Section~\ref{sec:whittaker-sums}. This proves~\eqref{eq:unram-factorization}.

%======================================================================
\section{Determinants, cohomology, and the epsilon factor}
\label{sec:det-cohom-eps}
%======================================================================

In this section we localize the integral Hecke algebra $H$ at each maximal ideal above $\varpi$, attach a continuous Galois representation via Lafforgue's correspondence in ranks strictly below $n$, express the unramified Euler products of~\eqref{eq:unram-factorization} through Witte's noncommutative $L$-functions, and determine the global epsilon factor and Euler characteristic modulo $\varpi$.

Fix a maximal ideal $\fn$ of the finite-type $k$-algebra $H/\varpi H$, let $\fm \subset H$ be its preimage in $H$, and let $R_0 = \widehat{H}_{\fm}$ be the $\fm$-adic completion of $H$, with maximal ideal $\fm_0$ and finite residue field $\kappa$. Because each $L_\tau$ is finite over $H$ (being finite over $\cH_u$), completion at $\fm$ decomposes each $L_\tau \otimes_H R_0$ into a finite product of complete local rings $T_\tau$ (which we call the \emph{test rings}). By flatness of completion on the Noetherian ring $H$ and its finite module $\cM_{\cO}$, the injections of Lemma~\ref{lem:integral-sep} persist upon completion:
\[
  R_0 \hookrightarrow \prod_\tau T_\tau, \qquad
  \cM_{\cO} \otimes_H R_0 \hookrightarrow \bigoplus_\tau T_\tau^{b_\tau},
\]
where we henceforth let $\tau$ index the resulting local test rings $T_\tau$ directly.

For each test ring $T_\tau$ arising from a standard Levi subgroup $\prod_{i=1}^a \GL_{m_i} \subset \GL_{n-1}$ (note that every block satisfies $m_i \le n - 1 < n$), Lafforgue's characteristic-zero correspondence~\cite[Th\'eor\`eme~VI.9]{Laf02} attaches to each untwisted inducing cuspidal eigenform a continuous irreducible rank-$m_i$ $\ell$-adic representation of $\pi_1(U)$, realized on our chosen stable $\cO$-lattice from Section~\ref{sec:spectral-tests}. Define the rank-$(n-1)$ representation $\sigma_\tau \colon \pi_1(U) \to \GL_{n-1}(T_\tau)$ to be the direct sum of these $a$ lattice representations, with the $i$-th summand twisted by the unramified character $z_i^{\deg(-)}$. Each twist is continuous on $\pi_1(U)$ because in every finite quotient $T_\tau/\fm_{T_\tau}^s$ the image of the unit $z_i$ belongs to a finite multiplicative group and therefore has finite order.

Let $C_0 \subset \prod_\tau M_{n-1}(T_\tau)$ denote the $R_0$-linear span of the tuples $\sigma(\gamma) = (\sigma_\tau(\gamma))_\tau$ as $\gamma$ ranges over $\pi_1(U)$. Clearly $C_0$ is a unital $R_0$-subalgebra of the finite $R_0$-module $\prod_\tau M_{n-1}(T_\tau)$; since $R_0$ is Noetherian, $C_0$ is finite over $R_0$, and by the Artin--Rees lemma its subspace topology induced from $\prod_\tau M_{n-1}(T_\tau)$ coincides with its $\fm_0$-adic topology.

For every unramified Frobenius element $\Fr_v$ ($v \notin S$), the characteristic coefficients of $\sigma(\Fr_v)$ coincide with the elementary symmetric functions of the Satake parameters at $v$, and hence belong to $R_0 \subset \prod_\tau T_\tau$. By Chebotarev density and the closedness of $R_0$ in $\prod_\tau T_\tau$, all characteristic coefficients of $\sigma(\gamma)$ lie in $R_0$ for every $\gamma \in \pi_1(U)$.

We upgrade these traces and characteristic polynomials to a multiplicative polynomial law on all matrix algebras over $C_0$. For every integer $a \ge 1$, evaluating ordinary determinants of $a \times a$ matrices over $C_0$ inside $\prod_\tau M_{a(n-1)}(T_\tau)$ defines a degree-$a(n-1)$ multiplicative polynomial law $D$ valued in $R_0$. To verify that the polynomial coefficients indeed lie in $R_0$, choose a finite set of $R_0$-module generators $c_1, \dots, c_b$ of $M_a(C_0)$ of the form $E_{pq} \otimes \sigma(\gamma_s)$ (where $E_{pq} \in M_a(R_0)$ is a standard matrix unit and $\gamma_s \in \pi_1(U)$), with $R_0$-linear relations $r_j = (r_{j1}, \dots, r_{jb}) \in R_0^b$ ($\sum_{i=1}^b r_{ji} c_i = 0$). Any word in the generators $c_1, \dots, c_b$ is either $0$, a single off-diagonal block $E_{pq} \otimes \sigma(\gamma)$ ($p \neq q$, whose characteristic polynomial is $X^{a(n-1)}$), or a diagonal block $E_{pp} \otimes \sigma(\gamma)$ (whose characteristic polynomial has coefficients in $R_0$). By Amitsur's formula~\cite[Lemma~1.12(ii)]{Che14}, the universal polynomial $P(X_1, \dots, X_b) = \det\bigl(\sum_{i=1}^b X_i c_i\bigr)$ has coefficients in $R_0$. Furthermore, presentation independence $P\bigl((X_i + \sum_j Z_j r_{ji})_i\bigr) = P(X)$, multiplicativity $D(AB) = D(A)D(B)$, compatibility with block direct sums, and invariance under elementary transvections $D(I_a + x E_{pq}) = 1$ ($p \neq q$, $x \in C_0$) all hold as universal polynomial identities over $R_0$ by injectivity of $R_0 \hookrightarrow \prod_\tau T_\tau$.

By right exactness of the tensor product, $D$ extends canonically to a multiplicative polynomial law on $M_a(C_0 \otimes_{R_0} S')$ for every commutative $R_0$-algebra $S'$, and because it vanishes on elementary matrices it descends to a group homomorphism
\[
  D \colon K_1(C_0 \otimes_{R_0} S') \longrightarrow (S')^\times.
\]
More generally, for an automorphism $b$ of a finitely generated projective right $(C_0 \otimes_{R_0} S')$-module $P$, choose a projective complement $Q$ with $P \oplus Q$ free and set $D(b) \coloneqq D(b \oplus \id_Q) \in (S')^\times$; independence of the choice of $Q$ and basis follows immediately from stabilization and conjugation invariance. Transposing matrices defines the analogous determinant law $D^{\op}$ over the opposite ring $C_0^{\op}$, satisfying $D^{\op}(b^\vee) = D(b)$ for the dual automorphism $b^\vee$ on $P^\vee = \Hom(P, C_0 \otimes_{R_0} S')$. In particular, for any endomorphism $b$ of a finite projective module $P$, applying $D$ to $1 - T(b \oplus 0_Q)$ on $P \oplus Q$ shows that $D(1 - Tb) \in S'[T]$ is a polynomial with constant coefficient $1$.

%----------------------------------------------------------------------
\subsection{Two coefficient changes}
\label{subsec:two-coeff-changes}
%----------------------------------------------------------------------

We next pass to a larger complete discrete valuation ring $\cO_{L'}$ whose residue field $L'$ splits the local Frobenius eigenvalues at $S$ and the residual simple factors of $C_0$.

Choose a finite field extension $L' = k'((t'))$ of $k((t))$ containing all eigenvalues of $E(\Fr_x)$ for every $x \in S$, whose finite residue field $k'$ contains $\kappa$, the residue fields of all test rings $T_\tau$ above $\fm$, and the centers of all simple factors of the finite semisimple algebra $(C_0/\fm_0 C_0)/\rad(C_0/\fm_0 C_0)$. Let $\Lambda_{L'}$ be the Cohen ring of $L'$ constructed as the $\ell$-adic completion of $W(k')[[\tilde{t}]][\tilde{t}^{-1}]$. Explicitly, elements of $\Lambda_{L'}$ are doubly infinite Laurent series $\sum_{r \in \ZZ} a_r \tilde{t}^r$ with $a_r \in W(k')$ tending to $0$ $\ell$-adically as $r \to -\infty$. Then $\Lambda_{L'}$ is a complete discrete valuation ring with uniformizer $\ell$, residue field $L'$ (sending $\tilde{t} \mapsto t'$), containing $W(k)$, and of cardinality $\fc = |\CC|$. Because $\cO = W(k)[\varpi]$ is generated over $W(k)$ by a root of an Eisenstein polynomial, the tensor product
\[
  \cO_{L'} = \cO \otimes_{W(k)} \Lambda_{L'}
\]
is again a complete discrete valuation ring with uniformizer $\varpi$, residue field $L'$, and cardinality $\fc$.

Let $\cO_0 = \cO \otimes_{W(k)} W(\kappa)$ denote the unique unramified extension of $\cO$ with residue field $\kappa$. Using the unique lift of $\kappa/k$ to $R_0$, present $R_0$ as a quotient of a formal power series ring $S_0 = \cO_0[[X_1, \dots, X_r]]$. Because $\kappa/k$ is finite separable and $\cO_{L'}$ is henselian with residue field $L' \supset k' \supset \kappa$, we have a canonical decomposition
\[
  \cO_0 \otimes_{\cO} \cO_{L'} \simeq \prod_{\iota \colon \kappa \hookrightarrow k'} \cO_{L'},
\]
indexed by the $k$-embeddings $\iota \colon \kappa \hookrightarrow k'$. Completing $S_0 \otimes_{\cO} \cO_{L'}$ at the ideal $(\varpi, X_1, \dots, X_r)$ produces
\[
  S_0^\wedge = \prod_{\iota \colon \kappa \hookrightarrow k'} \cO_{L'}[[X_1, \dots, X_r]].
\]
Because the regular sequence $\varpi, X_1, \dots, X_r$ of $S_0$ remains regular on each factor $\cO_{L'}[[X_1, \dots, X_r]]$, the Koszul resolution and the local flatness criterion show that $S_0 \to S_0^\wedge$ is faithfully flat. Base-changing along $S_0 \twoheadrightarrow R_0$ yields a faithfully flat homomorphism
\[
  R_0 \longrightarrow R_0^\wedge \coloneqq R_0 \otimes_{S_0} S_0^\wedge \simeq \prod_{\iota \colon \kappa \hookrightarrow k'} R_\iota,
\]
where each local factor $R_\iota$ is a complete Noetherian local $\cO_{L'}$-algebra with residue field $L'$.

Each test ring $T_\tau$ is finite over $R_0$, so its maximal-ideal topology coincides with its $\fm_0$-adic topology. Because $T_\tau$ is finitely presented over $R_0$, we have a canonical isomorphism
\[
  T_\tau \otimes_{R_0} R_0^\wedge \simeq \varprojlim_j \bigl((T_\tau / \fm_0^j T_\tau) \otimes_{\cO} \cO_{L'}\bigr);
\]
indeed, both sides are complete and have identical reductions modulo $\fm_0^j$, as one verifies first for $S_0$ by truncating power series and then for any finite $S_0$-module by a finite presentation. Recall that $T_\tau$ is the completion of a Laurent ring $L_\tau = \cO[z_1^{\pm 1}, \dots, z_a^{\pm 1}]$ at a closed point whose residue field embeds into $k'$. Lifting the residue coordinates of $z_1, \dots, z_a$ to the unramified lift of that residue field and taking differences with $z_i$ expresses $T_\tau$ as a formal power series ring in $a$ variables over that unramified lift; splitting the residue field over $k'$ therefore decomposes $T_\tau \otimes_{R_0} R_0^\wedge$ into a finite product of power series domains
\[
  B_\tau = \cO_{L'}[[w_1, \dots, w_a]], \qquad z_i = \zeta_i + w_i \quad (\zeta_i \in \cO_{L'}^\times).
\]

Now fix one embedding $\iota \colon \kappa \hookrightarrow k'$, put $R = R_\iota$, and set $C = C_0 \otimes_{R_0} R$. By flatness of $R_0 \to R$, the injections over $R_0$ base-change to injections
\begin{equation}
\label{eq:R-B-injections}
  R \hookrightarrow \prod_\tau B_\tau, \qquad
  \cM_{\cO} \otimes_H R \hookrightarrow \bigoplus_\tau B_\tau^{b_\tau},
\end{equation}
where $\tau$ runs over the local factors $B_\tau$ lying over $R$. (We caution that neither map in~\eqref{eq:R-B-injections} need remain injective after reducing modulo $\varpi$; our comparison in Appendix~\ref{app:comparison} will take place in characteristic zero before reducing modulo $\varpi$.)

For the equal-characteristic coefficient change, view $\sigma$ as the free right $C_0$-module of rank $1$ equipped with the left action of $\pi_1(U)$ by left multiplication by $\sigma(\gamma)$. Tensoring $\sigma \bmod \varpi$ with the lattice $E_{\lat}$ over $k[[t]]$ defines a continuous representation of $\pi_1(U)$ over $(C_0/\varpi C_0)[[t]]$. Write $A_j = C_0/(\varpi, \fm_0^j) C_0$, which is finite-dimensional over $k$. Because $k[[t]] \subset L'$, we obtain a canonical ring homomorphism
\begin{equation}
\label{eq:eq-char-change}
  (C_0/\varpi C_0)[[t]]
  = \varprojlim_j A_j[[t]]
  \longrightarrow \varprojlim_j (A_j \otimes_k L')
  \longrightarrow \overline{C} \coloneqq C/\varpi C,
\end{equation}
where the last arrow projects onto the factor corresponding to our chosen embedding $\iota \colon \kappa \hookrightarrow k'$. Indeed, modulo $\fm_0^j$ the completed coefficient extension modulo $\varpi$ is simply the ordinary tensor product over $k$ with $L'$ prior to this projection. The analogous homomorphism on the central rings $R_0/\varpi R_0[[t]] \to R/\varpi R$ commutes with the determinant law $D$, since $C_0$ is finitely presented over $R_0$. Note carefully the order of operations in~\eqref{eq:eq-char-change}: for each fixed $j$, one first takes the $t$-adic inverse limit over $A_j[t]/(t^r)$, and only afterwards extends scalars from $k[[t]]$ to $L'$ (where $t$ is inverted).

%----------------------------------------------------------------------
\subsection{Perfect complexes and partial Euler products}
\label{subsec:perfect-complexes}
%----------------------------------------------------------------------

Let $\Lambda$ be one of the adic $\Zl$-algebras considered below (such as $C_0$, $\Lambda_t = (C_0/\varpi C_0)[[t]]$, their opposite rings, or central power series rings over them), and let $V$ be a continuous representation of $\pi_1(U)$ on a finitely generated projective right $\Lambda$-module. We consider the geometric compactly supported, ordinary, and boundary cohomology complexes
\[
  K_c(V) = R\Gamma_c(U_{\Fqb}, V), \qquad
  K_o(V) = R\Gamma(U_{\Fqb}, V), \qquad
  P_S(V) = \bigoplus_{x \in S} \bigoplus_{\bar{x} \mid x} R\Gamma(I_{\bar{x}}, V).
\]
Here the dual $V^\vee = \Hom_\Lambda(V, \Lambda)$ is naturally a right $\Lambda^{\op}$-module with the contragredient $\pi_1(U)$-action. Whenever we apply Witte's left-module results~\cite{Wit08, Wit09, Wit14, Wit17}, we apply them over $\Lambda^{\op}$ for $V$ and over $\Lambda$ for $V^\vee$, identifying $K_1(\Lambda^{\op})$ with $K_1(\Lambda)$ via matrix transposition. For a termwise automorphism $b = (b^i)_i$ of a strict perfect complex $P^\bullet$, we write
\[
  [b \mid P^\bullet] = \prod_i [b^i]^{(-1)^i} \in K_1(\Lambda),
\]
and we define the global epsilon class and noncommutative partial $L$-function by
\[
  e_U(V) = [-\Fr \mid K_c(V)]^{-1} \in K_1(\Lambda), \qquad
  L_U(V, T) = [1 - T\Fr \mid K_c(V)]^{-1} \in K_1(\Lambda[[T]]).
\]
Throughout, we adopt the cofibration conventions of~\cite[Definitions~3.3, 3.6, and~5.2]{Wit14} (also when citing~\cite{Wit09}); in particular, a cofibration of strictly perfect complexes is a degreewise injection whose cokernel is strictly perfect.

Write $J = \rad(\Lambda)$ for the Jacobson radical of $\Lambda$, so that $\Lambda = \varprojlim_s \Lambda/J^s$ with finite quotients~\cite[Definition~3.1]{Wit09}. For $\Lambda = C_0$ one may equally use the ideal $\fm_0 C_0$, and for $\Lambda_t = (C_0/\varpi C_0)[[t]]$ one may equally use $(\fm_0, t)\Lambda_t$: in each case the indicated ideal lies in $J$ by completeness, and the quotient is finite with nilpotent radical, so its powers are cofinal with the powers of $J$. The same applies to the opposite rings and, adjoining the power series variable to the ideal of definition, to central power series rings such as $\Lambda[[T]]$.

\subsubsection*{Base change}
For any finite quotient $A$ of $\Lambda$ by an open two-sided ideal, the étale sheaf $V_A = V \otimes_\Lambda A$ on $U$ is locally constant constructible with projective right $A$-module stalks, and reductions between finite quotients are given by ordinary tensor product; thus $(V_A)_A$ forms a perfect adic system~\cite[Definition~2.5]{Wit17}. For every finite left $A$-module $M$, we have canonical base-change isomorphisms
\[
  K_c(V_A) \otimesL_A M \simeq K_c(V_A \otimes_A M), \qquad
  K_o(V_A) \otimesL_A M \simeq K_o(V_A \otimes_A M)
\]
by~\cite[Example~4.6.3(2) and Proposition~4.6.6]{Wit08}, because $U$ is smooth and separated of finite type over $\Fq$ and $p$ is invertible in $A$. Indeed, the comparison is immediate for bounded complexes of finite free $A$-modules. Resolving $M$ by finite free left $A$-modules in nonpositive cohomological degrees, the quotient by the truncation retaining degrees $\ge -r$ contributes only in cohomological degrees $\le 1 - r$ on both sides (since the stalks of $V_A$ are flat over $A$ and $U_{\Fqb}$ has cohomological dimension at most $2$); this verifies the isomorphism in every fixed degree. For a bimodule $M$, one checks the natural comparison map after forgetting the second module action. Finiteness of cohomology and the resulting Tor amplitude imply that $K_c(V_A)$ and $K_o(V_A)$ are perfect complexes of $A$-modules of Tor amplitude contained in $[0, 2]$.

\subsubsection*{The boundary complex}
Fix $x \in S$ and a geometric point $\bar{x}$ lying over $x$, and let $H_{\bar{x}} = \ker(I_{\bar{x}} \twoheadrightarrow \Zl(1))$ be the prime-to-$\ell$ inertia subgroup (containing wild inertia). Set $N = V_A^{H_{\bar{x}}}$. Because every finite quotient of $H_{\bar{x}}$ has order prime to $\ell$, averaging over the finite image of $H_{\bar{x}}$ yields an idempotent projector exhibiting $N$ as a projective direct summand of $V_A$ whose formation commutes with arbitrary base change. Choose a topological generator $\tau$ of the tame pro-$\ell$ quotient $\Zl(1)$ and a lift $\phi$ of geometric Frobenius at $x$. Because \emph{arithmetic} Frobenius raises prime-to-$p$ roots of unity to the $q_x$-th power, geometric Frobenius satisfies $\phi^{-1}\tau\phi = \tau^{q_x}$ in $\Zl(1)$.

We claim that the inertia cohomology complex $R\Gamma(I_{\bar{x}}, V_A)$ together with its return geometric Frobenius action is represented in degrees $0$ and $1$ by
\[
  \bigl[\, N \xrightarrow{\;\tau - 1\;} N \,\bigr], \qquad
  F^0 = \phi, \qquad F^1 = \phi\, s_x(\tau), \qquad
  s_x(\tau) = \sum_{i=0}^{q_x - 1} \tau^i.
\]
Indeed, consider the two-term free resolution of the trivial module over $\Zl[[\Zl(1)]]$ with differential $\tau - 1$. The ring automorphism $\alpha(\tau) = \tau^{q_x}$ lifts to this resolution by $\alpha$ in homological degree $0$ and $r \mapsto \alpha(r) s_x(\tau)$ in homological degree $1$, since $\alpha(\tau - 1) = \tau^{q_x} - 1 = (\tau - 1) s_x(\tau)$. Applying continuous $\Hom$ into $N$ and acting by $\phi$ on values gives $F^0 = \phi$ and $F^1 = \phi s_x(\tau)$, which form a chain map because
\[
  (\tau - 1)\phi = \phi(\phi^{-1}\tau\phi - 1) = \phi(\tau^{q_x} - 1) = \phi s_x(\tau)(\tau - 1).
\]
Notice that the augmentation of $s_x(\tau)$ is $q_x \in \Zl^\times$ (a unit even for $\ell = 2$, as $p \neq \ell$), so $s_x(\tau)$ is invertible in $\Zl[[\Zl(1)]]$ and $F^1$ is an automorphism. (Compare~\cite[\S4.1, p.~17]{Wit17} for commutative coefficients, noting that for geometric Frobenius the conjugation relation in $\Zl(1)$ should read $\phi\tau\phi^{-1} = \tau^{q_x^{-1}}$.) Over $x$, geometric Frobenius permutes the $\deg x$ geometric points $\bar{x} \mid x$ cyclically, with the return map $(F^0, F^1)$ on the final step of the cycle. For fixed choices of $\tau$ and $\phi$, averaging in a common finite image shows that these explicit models commute strictly with reduction of coefficients.

\subsubsection*{Adic models and minimality}
By~\cite[Proposition~5.2.3, Definition~5.4.13, and Proposition~5.5.7]{Wit08}, the inverse systems of geometric complexes over the finite quotients $\Lambda/J^s$ admit perfect limits over $\Lambda$. By~\cite[Proposition~3.7]{Wit14}, we may represent these limits by strictly perfect complexes (bounded complexes of finitely generated projective right $\Lambda$-modules) with the prescribed reductions modulo $J^s$. For a continuous bimodule that is finitely generated projective over an adic target of the same kind, reduction modulo any open target ideal factors on the left through a finite quotient of the source; the natural base-change comparisons of complexes are quasi-isomorphisms by~\cite[Proposition~5.9]{Wit14} for compact supports and~\cite[\S2.2]{Wit17} for ordinary sections. For the compatibility on $K$-groups of the two tensor functors and of compact supports with coefficient change, see~\cite[Propositions~3.10 and~4.11]{Wit09} (or~\cite[Definition~3.9 and Proposition~5.9]{Wit14}). In particular, to evaluate a regular system for a finite group on a characteristic-zero representation, one first tensors with a stable lattice over the integers of a finite extension of $\Ql$ and then inverts $\ell$.

Furthermore, we may take our strict perfect models to be \emph{minimal}, meaning that all differentials vanish modulo $J = \rad(\Lambda)$. Indeed, if a differential $d^i \colon P^i \to P^{i+1}$ is nonzero modulo $J$, choosing a projective cover of $\im(d^i \bmod J)$ and lifting idempotents modulo $J$ splits off summands between which $d^i$ induces an isomorphism modulo $J$; by Nakayama's lemma, this block of $d^i$ is already an isomorphism over $\Lambda$, so we may split off the resulting contractible two-term summand. Repeating this in consecutive degrees yields a minimal model. Any homotopy equivalence between minimal strict perfect models is an isomorphism modulo $J$ and hence an actual isomorphism of complexes by Nakayama's lemma; in particular, geometric Frobenius on a minimal model is represented by an honest chain automorphism. Clearly reduction modulo $J^s$ preserves minimality.

For any two strict perfect complexes $P, Q$ over $\Lambda$ with reductions $P_s, Q_s$ over $\Lambda_s = \Lambda/J^s$, the derived morphism groups satisfy
\[
  \Hom_{D(\Lambda)}(P, Q) \simeq \varprojlim_s \Hom_{D(\Lambda_s)}(P_s, Q_s).
\]
Indeed, the mapping complexes $\Hom^\bullet_{\Lambda_s}(P_s, Q_s)$ have termwise surjective transition maps (by projectivity of $P$) and inverse limit $\Hom^\bullet_\Lambda(P, Q)$. Because their $H^{-1}$ groups are finite, the $\varprojlimone$ obstruction in degree $0$ vanishes. In particular, compatible families of finite-level derived morphisms uniquely determine derived morphisms over $\Lambda$.

\subsubsection*{Duality}
There is a Frobenius-equivariant isomorphism in the derived category of right $\Lambda^{\op}$-modules:
\[
  K_c(V^\vee) \simeq K_o(V)^\vee[-2](-1).
\]
Indeed, apply~\cite[Corollary~4.12]{Wit17} with $(C, V, W, U) = (X, U, X, U)$ and $T = V^\vee$, taking the auxiliary extension to be the constant $\Zl$-extension. At every point $v \in U$, inertia acts trivially on $T$, so $H^1(I_v, T) = T(-1)$ is projective~\cite[Definition~3.10 and Example~3.11(1)]{Wit17}, and the geometric duality formula of~\cite[Corollary~4.12]{Wit17} identifies the dual of $K_o(V)(1)$ with $K_c(V^\vee)[2]$.

To verify the Frobenius action explicitly at each finite quotient $A$, consider the canonical evaluation pairing $\Hom_A(V_A, A) \otimes_{\Zl} V_A \to A$, followed by cup product and the geometric trace map in degree $2$~\cite[Corollaries~4.11 and~4.12]{Wit17}. All three maps are Frobenius-equivariant, and the trace map takes values in $A(-1)$. For every simple right $A$-module $M$ (automatically killed by $\ell$), write $M^* = \Hom_{\Fl}(M, \Fl)$; then
\[
  M \otimes_A \Hom_A(V_A, A) \simeq \Hom_A(V_A, M) \simeq \Hom_{\Fl}(V_A \otimes_A M^*, \Fl),
\]
and the exact same natural identifications hold termwise on finite projective models. By base change, the pairing therefore reduces modulo $M$ to ordinary Poincar\'e duality over $\Fl$. The cone of the duality morphism is perfect and has acyclic derived tensor product with every simple right $A$-module $M$; taking a minimal model shows that this cone is zero. Compatibility under reduction across all finite levels $A$ yields the asserted Frobenius-equivariant isomorphism over $\Lambda$.

\subsubsection*{Frobenius on the localization triangle}
Let $j \colon U \hookrightarrow X$ and $i \colon S \hookrightarrow X$ be the open and closed immersions. Applying geometric global sections to the localization triangle $j_! V_A \to Rj_* V_A \to i_* i^* Rj_* V_A \xrightarrow{+1}$ and rotating gives the distinguished triangle
\[
  P_S(V_A)[-1] \longrightarrow K_c(V_A) \longrightarrow K_o(V_A) \longrightarrow P_S(V_A),
\]
since the geometric stalks of $Rj_* V_A$ at $\bar{x} \mid x \in S$ compute the inertia cohomology $R\Gamma(I_{\bar{x}}, V_A)$. Taking first the derived direct image to $\Spec \Fq$ produces complexes of discrete Galois modules with these geometric stalks; restricting from $\Gal(\Fqb/\Fq)$ to the infinite cyclic subgroup generated by geometric Frobenius $\Fr$ is exact and yields a distinguished triangle in the derived category of $B = A[u, u^{-1}]$-modules, where $u$ is central and acts by $\Fr$. Because we will later apply algebraic coefficient changes directly to this cone, we spell out its strict model explicitly.

Let $P$ and $Q$ be minimal strict perfect models over $A$ of $P_S(V_A)[-1]$ and $K_c(V_A)$ respectively, with chain automorphisms $F_P$ and $F_Q$ representing geometric Frobenius. Put $P_B = P \otimes_A B$. The augmentation
\[
  T(P) = \Cone\bigl(P_B \xrightarrow{\;u - F_P\;} P_B\bigr) \longrightarrow P
\]
is a bounded projective $B$-resolution of $P$: the map $u - F_P$ is degreewise injective (by comparing the highest power of $u$), and its cokernel is evaluation at $u = F_P$. Given an $A$-linear quasi-isomorphism $f$ from $P$ to the original complex of $B$-modules, choose an $A$-linear homotopy $H$ satisfying $dH + Hd = uf - fF_P$; then extending $f$ and $H$ $B$-linearly on the two summands of $T(P)$ defines a $B$-linear quasi-isomorphism from $T(P)$ to the original complex (since composing with the $A$-linear section $x \mapsto (x \otimes 1, 0)$ recovers $f$). The exact same construction applies to $Q$.

Since $T(P)$ is bounded projective over $B$, the $B$-linear morphism $P_S(V_A)[-1] \to K_c(V_A)$ is represented by a $B$-linear chain map $T(P) \to Q$, which is equivalent to a pair $(a, h)$ consisting of an $A$-linear chain map $a \colon P \to Q$ and a degree-$(-1)$ $A$-linear homotopy $h \colon P \to Q$ satisfying
\[
  d_Q h + h d_P = F_Q a - a F_P.
\]
Equipping $\Cone(a) = Q \oplus P[1]$ with the standard cone differential $(y, x) \mapsto (d_Q y + ax, -d_P x)$, the geometric cone $K_o(V_A)$ with its Frobenius action is represented by
\[
  \Cone(a), \qquad F = \begin{pmatrix} F_Q & h \\ 0 & F_P \end{pmatrix}.
\]
Indeed, mapping $\Cone(T(P) \to Q)$ to $\Cone(a)$ via the identity on $Q$, via $x \otimes 1 \mapsto (0, x)$ on $P_B[1]$, and via $0$ on $P_B[2]$, and extending $B$-linearly using $F$, defines a $B$-linear chain map (on $P_B[2]$ the chain identity reads $(hx, 0) - F(0, x) + (0, F_P x) = 0$) whose quotient modulo $Q$ is the shifted augmentation $T(P)[1] \to P[1]$, hence a quasi-isomorphism.

To lift this strict cone representation to the adic ring $\Lambda$, fix minimal models over $\Lambda$ for $P_S(V)[-1]$, $K_c(V)$, and $K_o(V)$ together with identifications of their reductions over $\Lambda_s = \Lambda/J^s$ with the finite-level systems. The comparison morphisms for $j_!$, $Rj_*$, and geometric global sections commute with reduction~\cite[Definition~5.4.13 and Proposition~5.5.7]{Wit08}. Moreover, the map $j_! V_A \to Rj_* V_A$ is uniquely characterized by restricting to the identity on $U$, and $Rj_* V_A \to i_* i^* Rj_* V_A$ is the adjunction unit for $i^* \dashv i_*$; taking $D$ to be the level-$A$ term of a DG-flat system representing $Rj_* V$, the short exact sequence $0 \to j_! j^* D \to D \to i_* i^* D \to 0$ is split on every geometric stalk, so the comparison also commutes with the connecting morphism. Over each finite initial segment $\{\Lambda_1, \dots, \Lambda_s\}$ of the tower, choose compatible finite-level representatives of the arrows, Frobenius automorphisms, the homotopy $h$, a chain comparison between $\Cone(a)$ and the minimal model of $K_o(V)$, a homotopy inverse, and the homotopies witnessing the two inverse identities, compatibility with the localization triangle, and Frobenius commutation. Such data exist by performing the construction at level $\Lambda_s$ and reducing. Because all complexes are bounded complexes of finite modules, the set of compatible choices on each finite initial segment is finite and nonempty, so their inverse limit over $s$ is nonempty by compactness. By the mapping-complex limit above, the limiting maps represent the derived localization morphisms over $\Lambda$. Crucially, because the comparison between $\Cone(a)$ and the minimal model of $K_o(V)$ is a genuine homotopy equivalence over $\Lambda$, it remains a homotopy equivalence after \emph{any} algebraic extension of scalars on the strict models.

For $b(\Fr) = -\Fr$ or $b(\Fr) = 1 - Z\Fr^{-1}$, the degreewise split short exact sequence $0 \to Q \to \Cone(a) \to P[1] \to 0$ strictly commutes with $b(F)$ (and all quotients are strictly perfect). Since comparison along a quasi-isomorphism permits commutation up to homotopy~\cite[Proposition~3.11(2),(3)]{Wit09} (or~\cite[Proposition~3.10]{Wit14}), we obtain the multiplicativity identity
\[
  [b(\Fr) \mid K_o(V)] = [b(\Fr) \mid K_c(V)] \cdot [b(\Fr) \mid P_S(V)],
\]
which holds in $K_1(\Lambda)$ (for $-\Fr$) and in $K_1(\Lambda[[Z]])$ (for $1 - Z\Fr^{-1}$, reducing modulo $Z^d$ and passing to the limit via~\cite[Proposition~3.5]{Wit09}). By the same additivity applied to the skeletal filtration by terms (using that shifting by $[1]$ inverts the $K_1$-class via the cone of the identity), $[b(\Fr) \mid -]$ equals the alternating product defined earlier; in particular, it is completely independent of the off-diagonal homotopy entry $h$.

\subsubsection*{The two specializations and Witte's trace formula}
We apply the above formalism to two specializations of $\sigma$:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
  \item \emph{To each test ring $T_\tau$:} Tensoring over $C_0$ with the column bimodule $T_\tau^{n-1}$ (free on the right over $T_\tau$) yields the direct sum of the geometric complexes of the fixed untwisted inducing systems extended to $T_\tau$, with Frobenius multiplied by $z_i$ on the $i$-th summand (since at each finite level the twists $z_i^{\deg(-)}$ are geometrically trivial and acquire $z_i^{\deg x}$ upon traversing the $\deg x$-orbit over $x$). We then extend scalars algebraically to $B_\tau$ and $K_\tau = \Frac(B_\tau)$.
  \item \emph{To $E \otimes \sigma$ over $\overline{C}$:} Put $\Lambda_t = (C_0/\varpi C_0)[[t]]$ and $\bar\sigma = \sigma \bmod \varpi$. In~\eqref{eq:eq-char-change}, the tensor product of $E_{\lat}$ with $\bar\sigma$ is formed over the completed coefficient ring $\Lambda_t$:
  \[
    V_t = E_{\lat} \otimes_{k[[t]]} \Lambda_t, \qquad \gamma(v \otimes c) = E_{\lat}(\gamma) v \otimes \bar\sigma(\gamma) c.
  \]
  We define the cohomology complexes of $E \otimes \sigma$ over $\overline{C}$ to be the algebraic extensions of scalars of the strict perfect models for $V_t$ along the homomorphism~\eqref{eq:eq-char-change} $\Lambda_t \to \overline{C}$, and extend the localization maps, their Frobenius homotopies, and the duality isomorphism by the exact same base change. Dualization on finite projective modules commutes with this extension (using the opposite ring map), and the $K_1$-localization identity transports directly from $\Lambda_t$.
\end{enumerate}

 Let $V_0$ be any finite-dimensional left module over $(C_0/\fm_0 C_0) \otimes_{\kappa, \iota} k'$ (so $\pi_1(U)$ acts on $V_0$ through a finite quotient), and put $V = V_0 \otimes_{k'} L'$. Tensoring the strict models of $K_c(E \otimes \sigma)$ and $K_o(E \otimes \sigma)$ over $\overline{C}$ with $V$ recovers the complexes of $E_{\lat} \otimes_k V_0$ over $k'[[t]]$ extended to $L'$. Indeed, the action of $\Lambda_t$ on $V$ factors through its continuous action on the free right $k'[[t]]$-module $V_0[[t]]$ followed by algebraic base change to $L'$; applying adic base change to $V_0[[t]]$ and associativity on strict projective models yields the claim.

Applying Witte's noncommutative trace formula~\cite[Definitions~6.1, 6.4, and~7.1, Lemma~6.2, Proposition~6.3, and Theorem~7.2]{Wit09} to $V_t$ and $V_t^\vee$ (noting that both $\Lambda_t$ and $\Lambda_t^{\op}$ are adic and $p$ is invertible) gives, for $H_v = E_{\lat}(\Fr_v) \otimes \bar\sigma(\Fr_v)$,
\[
  L_U(V_t, T) = \prod_{v \notin S} \bigl[1 - T^{\deg v} H_v\bigr]^{-1} \qquad \text{in } K_1(\Lambda_t[[T]]),
\]
and analogously for $V_t^\vee$ with an independent variable $W$ and the inverse transpose over $\Lambda_t^{\op}$.

Let $G$ be the finite monodromy group at a given finite quotient of $\Lambda_t$. By compactly supported base change, it suffices to verify the identity for the regular right $\Zl[G]$-module with $G$ acting on the left, since tensoring with the stalk of the finite-level system recovers the original system. Set $A = \Zl[G]$. The ratio of the two sides in $K_1(A[T]/T^r)$ equals $1$ at $T = 0$, and its determinant in every absolutely irreducible characteristic-zero representation of $G$ equals $1$ by the classical Grothendieck--Lefschetz trace formula~\cite[Th\'eor\`eme~VI.1]{Laf02} (evaluated on a stable lattice and inverted at $\ell$). Multiply a matrix representative in $\GL_N(A[T]/T^r)$ by the inverse of its constant term so that it has the form $I_N + T^m B \pmod{T^{m+1}}$ with $1 \le m < r$. Comparing the $T^m$-coefficient shows that every irreducible characteristic-zero character of $G$ vanishes on $\tr(B) = \sum_{i=1}^N B_{ii}$, which implies that the sum of the coefficients of $\tr(B) \in \Zl[G]$ over each conjugacy class of $G$ is zero. Consequently, $B \in M_N(A)$ is a finite sum of commutators $H Z H^{-1} - Z$ with $H \in \GL_N(A)$ and $Z \in M_N(A)$: indeed, conjugating $a E_{jj}$ by $I_N + E_{ij}$ ($i \neq j$) produces the off-diagonal difference $a E_{ij}$, permutation matrices move all diagonal entries into the $(1,1)$-slot, and in the $(1,1)$-slot it suffices to conjugate by elements of $G$. Since
\[
  H (I_N + T^m Z) H^{-1} (I_N + T^m Z)^{-1} \equiv I_N + T^m(H Z H^{-1} - Z) \pmod{T^{m+1}},
\]
stripping off these commutators inductively in $m = 1, \dots, r - 1$ proves that the ratio is trivial in $K_1(A[T]/T^r)$ for every prime $\ell$ (including $\ell = 2$).

Now fix $r \ge 1$. Reducing modulo $(\rad(\Lambda_t)^s, T^r)$ retains only the finitely many Euler factors with $\deg v < r$, independently of $s$. Because $\Lambda_t[T]/T^r$ is adic with cofinal ideals generated by powers of $\rad(\Lambda_t)$, passing to the limit via~\cite[Proposition~3.5]{Wit09} yields the same finite product modulo $T^r$ over $\Lambda_t$ (and likewise modulo $W^r$ for $V_t^\vee$). We may now apply the homomorphism~\eqref{eq:eq-char-change} followed by $D$ and $D^{\op}$ at every order $r$.

For each $v \notin S$ and an indeterminate $n \times n$ matrix $A$ over $R_0$, the image under $D$ of $1 - Z A \otimes \sigma(\Fr_v)$ coincides with $\det(1 - Z A \otimes \Sat_v)$ because both agree in every test ring $T_\tau$. Inverting $\det A$, the corresponding identity for $A^{-1} \otimes \Sat_v^{-1}$ follows from the definition of $D^{\op}$. Reducing modulo $\varpi$, specializing $A$ to $E(\Fr_v)$ via~\eqref{eq:eq-char-change}, and setting $W = q^{-1} T^{-1}$ in the dual expansion identifies the images over $R/\varpi R$ of the two unramified Euler products in~\eqref{eq:unram-factorization} precisely with
\[
  D L_U(E \otimes \sigma, T) \in (R/\varpi R)[[T]], \qquad
  D^{\op} L_U\bigl((E \otimes \sigma)^\vee, q^{-1} T^{-1}\bigr) \in (R/\varpi R)[[T^{-1}]].
\]

%----------------------------------------------------------------------
\subsection{The epsilon factor and Euler characteristic}
\label{subsec:eps-factor}
%----------------------------------------------------------------------

The following lemma controls both the global epsilon factor modulo $\varpi$ and the class of $K_c(E \otimes \sigma)$ in $K_0(\overline{C})$.

\begin{lemma}
\label{lem:eps-factor}
In $(R/\varpi R)^\times$ and $K_0(\overline{C})$, respectively, we have
\[
  D e_U(E \otimes \sigma) = \bigl(D e_U(\sigma)\bigr)^n, \qquad
  [K_c(E \otimes \sigma)] = n [K_c(\sigma)].
\]
\end{lemma}

\begin{proof}
\emph{Part 1: Triviality of $\SK_1$ after unramified base change.}
For any finite group $G$, let $\SK_1(\Zl[G]) = \ker\bigl(K_1(\Zl[G]) \to K_1(\Ql[G])\bigr)$. Write the Wedderburn decomposition $\Ql[G] \simeq \prod_i M_{n_i}(D_i)$, where each $D_i$ is a central division algebra over a finite extension $Z_i/\Ql$. By the Nakayama--Matsushima theorem~\cite[Satz~1]{NM43}, $\SK_1(D_i) = 0$ for every $i$, so the reduced norm induces an injection $K_1(\Ql[G]) \hookrightarrow \prod_i Z_i^\times$. Each embedding $Z_i \hookrightarrow \Qlb$ splits the factor $M_{n_i}(D_i)$ into a matrix algebra over $\Qlb$, and the determinant in the corresponding irreducible representation is precisely the composition of the reduced norm with that embedding. Thus $\SK_1(\Zl[G])$ is exactly the kernel of the product of all characteristic-zero representation determinants; the same characterization holds over the ring of integers of any finite extension of $\Ql$.

We first recall why there exists a finite unramified extension $W_1$ of $\Zl$ such that the scalar-extension homomorphism
\begin{equation}
\label{eq:SK1-zero}
  \SK_1(\Zl[G]) \longrightarrow \SK_1(W_1[G]) \quad \text{is zero.}
\end{equation}
Factor $|G| = |G|_\ell \cdot |G|_{\ell'}$ into its $\ell$-part and prime-to-$\ell$ part. Choose an integer $f \ge 1$ such that $|G|_{\ell'} \mid (\ell^f - 1)$, set $d = |G|_\ell$, and define the unramified extensions $W_0 = W(\FF_{\ell^f})$ and $W_1 = W(\FF_{\ell^{fd}})$ of $\Zl$. We prove that extension of scalars from $W_0$ to $W_1$ vanishes on $\SK_1(W_0[G])$, which immediately implies~\eqref{eq:SK1-zero}.

For any prime $s$, Swan's induction theorem expresses a positive multiple $a_s$ (with $\gcd(a_s, s) = 1$) of the trivial $\ZZ[G]$-lattice class as a $\ZZ$-linear combination of inductions from $s$-hyperelementary subgroups $H \subset G$~\cite[p.~210]{HL12}. Extending these integral lattices to $\Zl$ and applying Frobenius reciprocity~\cite[Proposition~4.2 and~\S4.c, Example~(i)]{CPT15} (noting that diagonal tensor product with a lattice preserves projectives, as seen on free modules, and commutes with passage to the fraction field), we obtain for $W \in \{W_0, W_1\}$ and any $x \in \SK_1(W[G])$, written additively,
\[
  a_s x = \sum_H \Ind_H^G\bigl(L_H \cdot \Res_H^G x\bigr),
\]
where the sum ranges over $s$-hyperelementary subgroups $H \subset G$ and each $L_H$ is a virtual $\Zl[H]$-lattice.

Let $x \in \SK_1(W_0[G])$, and let $y \in \SK_1(W_1[G])$ be its image under extension of scalars.
\begin{itemize}[leftmargin=1.8em]
  \item First take $s = \ell$. Any $\ell$-hyperelementary subgroup $H \subset G$ has the form $H = C_m \rtimes P_0$, where $C_m$ is cyclic of order $m$ prime to $\ell$ and $P_0$ is an $\ell$-group. Because $m \mid |G|_{\ell'} \mid (\ell^f - 1)$, all character idempotents $e_\chi$ ($\chi \in \widehat{C}_m$) of $W_0[C_m]$ are split over $W_0$. Grouping them into $P_0$-orbits yields a ring decomposition
  \[
    W_0[H] \simeq \prod_{\chi \in P_0 \backslash \widehat{C}_m} M_{[P_0 : P_\chi]}(W_0[P_\chi]),
  \]
  where $P_\chi \subset P_0$ is the stabilizer of $\chi$: explicitly, the corner $e_\chi W_0[H] e_\chi$ has $W_0$-basis $\{e_\chi h \mid h \in P_\chi\} \simeq W_0[P_\chi]$, and for coset representatives $s_i$ of $P_0/P_\chi$ the elements $e_{ij} = s_i e_\chi s_j^{-1}$ form a full system of matrix units (since $e_\chi s_j^{-1} s_k e_\chi = 0$ for $j \neq k$ by orthogonality of distinct character idempotents, giving $e_{ij} e_{kl} = \delta_{jk} e_{il}$, while $\sum_i e_{ii}$ is the central idempotent of the orbit). This Morita decomposition is compatible with unramified base change $W_0 \to W_1$. By Oliver's theorem~\cite[Theorem~3 and Proposition~21(i)]{Oli80}, the transfer homomorphism
  \[
    \SK_1(W_1[P_\chi]) \longrightarrow \SK_1(W_0[P_\chi])
  \]
  is the identity under the canonical identifications of both groups with the same quotient of $H_2(P_\chi, \ZZ)$. On the other hand, because $W_1$ is free of rank $d$ over $W_0$, extending scalars from $W_0$ to $W_1$ followed by transfer equals multiplication by $d$. Since $H_2(P_\chi, \ZZ)$ is annihilated by $|P_\chi|$, which divides $|G|_\ell = d$, extension of scalars from $W_0$ to $W_1$ vanishes on $\SK_1(W_0[P_\chi])$ for every orbit $\chi$. By Morita invariance and compatibility with induction, Swan induction at $s = \ell$ gives $a_\ell y = 0$.

  \item Suppose now for contradiction that $y \neq 0$. Since $a_\ell y = 0$, some multiple $z$ of $y$ in $\SK_1(W_1[G])$ has prime order $s$ dividing $a_\ell$; since $\gcd(a_\ell, \ell) = 1$, we have $s \neq \ell$. Consider any $s$-hyperelementary subgroup $H = C_m \rtimes S_0 \subset G$, where $S_0$ is an $s$-group and $s \nmid m$. The Sylow $\ell$-subgroup $P$ of $C_m$ is characteristic in $C_m$, hence normal in $H$, and the quotient $\Gamma = H/P$ has order prime to $\ell$. Put $k_1 = W_1/\ell W_1$. Because $|\Gamma| \mid |G|_{\ell'} \mid (\ell^f - 1)$, the finite field $k_1$ contains all $|\Gamma|$-th roots of unity, so $k_1[\Gamma]$ is split semisimple: indeed, the traces of all absolutely simple $\bar{k}_1[\Gamma]$-modules on elements of $\Gamma$ are sums of $|\Gamma|$-th roots of unity and thus lie in $k_1$, and these traces distinguish simple modules (by evaluating on matrix units over $\bar{k}_1$), so $\Gal(\bar{k}_1/k_1)$ fixes every simple isomorphism class; by Wedderburn's theorem, every simple factor of $k_1[\Gamma]$ is a matrix algebra over a finite extension of $k_1$ whose degree equals the length of the corresponding Frobenius orbit, hence $1$. Lifting one primitive diagonal idempotent per simple factor of $k_1[\Gamma]$ to $W_1[\Gamma]$, the action on the resulting projective left ideals identifies $W_1[\Gamma]$ with a finite product of matrix rings over $W_1$ (since it is an isomorphism modulo $\ell$ and both sides are finite free over $W_1$). Consequently $\SK_1(W_1[\Gamma]) = 0$.

  For every $r \ge 1$, the kernel $I_r = \ker\bigl((W_1/\ell^r W_1)[H] \twoheadrightarrow k_1[\Gamma]\bigr)$ is nilpotent: modulo $\ell$, $I_r$ is generated by the augmentation ideal of the cyclic $\ell$-group $P$ inside $k_1[H]$, which is nilpotent of index $|P|$ and $H$-conjugation-stable, so $I_r^{|P|} \subseteq \ell (W_1/\ell^r W_1)[H]$ and therefore $I_r^{r|P|} = 0$. Because $\Res_H^G z \in \SK_1(W_1[H])$ maps into $\SK_1(W_1[\Gamma]) = 0$, its image in $K_1(k_1[\Gamma])$ is trivial. Reducing modulo $\ell^r$, after stabilizing and lifting elementary matrices from $k_1[\Gamma]$, the image of $\Res_H^G z$ in $K_1((W_1/\ell^r W_1)[H])$ is represented by a matrix in $1 + M_b(I_r)$ for some $b \ge 1$. Because $I_r$ is a finite nilpotent ideal of $\ell$-power cardinality, $1 + M_b(I_r)$ is a finite $\ell$-group. Yet $z$ has prime order $s \neq \ell$, so the class of $\Res_H^G z$ vanishes in $K_1((W_1/\ell^r W_1)[H])$ for every $r \ge 1$. Since powers of $\ell$ are cofinal among the open ideals of $W_1[H]$,~\cite[Proposition~3.5]{Wit09} implies $\Res_H^G z = 0$ in $K_1(W_1[H])$. Applying Swan induction at $s$ yields $a_s z = 0$, contradicting $\gcd(a_s, s) = 1$ and the fact that $z$ has order $s$.
\end{itemize}
This completes the proof of~\eqref{eq:SK1-zero}.

\medskip
\noindent\emph{Part 2: Proof of $D e_U(E \otimes \sigma) = (D e_U(\sigma))^n$.}
Fix integers $r, j \ge 1$, and let $A = A_r^E$ and $B = B_j^\sigma$ be the finite quotient images of $E_r = E_{\lat} \bmod t^r$ and $\sigma_j = \sigma \bmod (\varpi, \fm_0^j)$, respectively. Note that $A$ is an unramified quotient of $\pi_1(X)$, while $B$ is a quotient of $\pi_1(U)$. Let $P$ and $Q$ be the right regular local systems of $\Zl[A]$ and $\Zl[B]$ on $U$ (with $\pi_1(U)$ acting by left multiplication through $A$ and $B$), and form their external tensor product $P \boxtimes Q$ over $\Zl[A \times B]$ pulled back along $\pi_1(U) \to A \times B$. Inside $K_1(\Zl[A \times B])$, define the class
\[
  e = e_U(P \boxtimes Q)\, e_U(Q)^{-1},
\]
where $e_U(Q)$ is extended from $\Zl[B]$ to $\Zl[A \times B]$ via the inclusion $B \hookrightarrow A \times B$.

Every irreducible $\Qlb$-representation of $A \times B$ has the form $P' \boxtimes Q'$ for irreducible representations $P'$ of $A$ and $Q'$ of $B$, of dimensions $a$ and $b$ respectively. Under the determinant on $P' \boxtimes Q'$, the class $e$ evaluates to $e_U(P' \otimes Q') / e_U(Q')^a$.

Set $u_x = \ord_x \omega + \mathbf{1}_{x \in S}$ for each $x \in |X|$. For $j \colon U \hookrightarrow X$, the conductor of $j_! Q'$ with respect to our rational differential $\omega$ is
\[
  a_x(j_! Q', \omega) = b \ord_x \omega + b + \Sw_x(Q') - \dim(j_! Q')_{\bar{x}}
\]
by~\cite[(3.1.5.1)--(3.1.5.2)]{Lau87}. Since $\dim(j_! Q')_{\bar{x}}$ equals $b$ for $x \in U$ and $0$ for $x \in S$, this conductor simplifies to $b u_x + \Sw_x(Q')$. Because $P'$ is lisse on the entire curve $X$ (hence unramified at every trait $X_{(x)}$), applying the unramified twisting formula~\cite[(3.1.5.6)]{Lau87} (which for $x \in S$ is the unramified twisting formula for $\varepsilon_0$ in~\cite[(3.2.2)]{Ces16}) inside Laumon's product formula~\cite[(3.1.1.5) and~(3.2.1.1)]{Lau87}—in which the common global factor $q^{ab(1 - g_X)}$ cancels—yields
\begin{equation}
\label{eq:laumon-ratio}
  \frac{e_U(P' \otimes Q')}{e_U(Q')^a}
  = \prod_{x \in |X|} \det P'(\Fr_x)^{b u_x + \Sw_x(Q')}.
\end{equation}

We now lift the right-hand side of~\eqref{eq:laumon-ratio} to $K_1(\Zl[A \times B])$. For each $x \in |X|$, let $g_x \in A$ denote the image of $\Fr_x$. Given any finitely generated projective right $\Zl[B]$-module $J$, define $\theta_x(J) \in K_1(\Zl[A \times B])$ to be the class of the automorphism (left multiplication by $g_x$ on $\Zl[A]$) $\otimes \id_J$ of the finite projective right $\Zl[A \times B]$-module $\Zl[A] \otimes_{\Zl} J$. Evaluating the determinant of $\theta_x(J)$ on $P' \boxtimes Q'$ yields $\det P'(g_x)^{\dim(J \otimes_{\Zl[B]} Q')}$. For each $x \in S$, let $I \subset B$ be the image of the inertia group at $x$, and define $S_x$ to be the $\Zl$-dual of the induction from $\Zl[I]$ to $\Zl[B]$ of the left Swan projective module $\Sw_I$ of~\cite[\S2.8, preceding~(2.8.2)]{Ces16}; set $S_x = 0$ for $x \notin S$. Using the coefficient of $1 \in B$ and Frobenius reciprocity for induction, we have
\[
  S_x \otimes_{\Zl[B]} Q' \simeq \Hom_{\Zl[I]}\bigl(\Sw_I, Q'|_I\bigr),
\]
whose $\Qlb$-dimension is precisely $\Sw_x(Q')$ by the Swan character pairing~\cite[(2.9.1)--(2.9.2)]{Ces16}.

Applying~\eqref{eq:SK1-zero} to the finite group $G = A \times B$, choose a finite unramified extension $W_1 = W(k_1)$ of $\Zl$ with $k \subset k_1$ on which $\SK_1(\Zl[A \times B]) \to \SK_1(W_1[A \times B])$ vanishes. Because the two sides agree under every characteristic-zero representation determinant by~\eqref{eq:laumon-ratio}, we obtain an exact equality in $K_1(W_1[A \times B])$:
\[
  e = \prod_{x \in |X|} \theta_x(\Zl[B])^{u_x}\, \theta_x(S_x) \qquad \text{in } K_1(W_1[A \times B]).
\]

Now reduce modulo $\ell$ and tensor with the bimodule $(E_r \otimes_k A_j) \otimes_k k_1$, where $A_j = C_0/(\varpi, \fm_0^j) C_0$ as in~\eqref{eq:eq-char-change} and $B$ acts on $A_j$ via $\sigma_j$. This bimodule is free of rank $n$ on the right over the ring $(A_j[t]/(t^r)) \otimes_k k_1$. Crucially, because $\det E = 1$, every matrix $E_r(g_x)$ lies in $\SL_n(k[t]/(t^r))$; over the local ring $k[t]/(t^r)$, every matrix of determinant $1$ is a product of elementary transvections. Each transvection acts on $n$ copies of the finite projective module obtained from $J$, and adjoining a projective complement makes it a block elementary matrix; hence every factor $\theta_x(J)$ maps to $1$ in $K_1\bigl((A_j[t]/(t^r)) \otimes_k k_1\bigr)$.

On the other hand, by perfect base change for $K_c$ (Section~\ref{subsec:perfect-complexes}), the left-hand side $e = e_U(P \boxtimes Q) e_U(Q)^{-1}$ maps to $e_U(E_r \otimes \sigma_j)\, e_U(\sigma_j^{\oplus n})^{-1}$. Thus $e_U(E_r \otimes \sigma_j) = e_U(\sigma_j)^n$ in $K_1\bigl((A_j[t]/(t^r)) \otimes_k k_1\bigr)$. Applying the determinant law $D$ over $(R_0/(\varpi, \fm_0^j))[t]/(t^r) \otimes_k k_1$ yields a scalar equality, which descends to $(R_0/(\varpi, \fm_0^j))[t]/(t^r)$ by faithful flatness of $k \hookrightarrow k_1$ (even though $k_1$ depends on $r$ and $j$). Taking the inverse limit first in $r \to \infty$ (with $j$ fixed), then in $j \to \infty$, and finally pushing forward along the homomorphism~\eqref{eq:eq-char-change} gives $D e_U(E \otimes \sigma) = (D e_U(\sigma))^n$ in $(R/\varpi R)^\times$.

\medskip
\noindent\emph{Part 3: Proof of $[K_c(E \otimes \sigma)] = n[K_c(\sigma)]$ in $K_0(\overline{C})$.}
Put $A_0 = C_0/\fm_0 C_0$ and $A_0^{\ssimp} = A_0/\rad(A_0)$. On our chosen local factor $R = R_\iota$, we claim that
\[
  \overline{C} / \rad(\overline{C}) \simeq A_0^{\ssimp} \otimes_{\kappa, \iota} L' \simeq \prod_i M_{d_i}(L').
\]
Indeed, because $R$ is a complete local $\cO_{L'}$-algebra with residue field $L'$ and $\overline{C}$ is finite over $R/\varpi R$, the maximal ideal $\fm_R$ generates a two-sided ideal contained in $\rad(\overline{C})$, and the quotient $\overline{C}/\fm_R \overline{C}$ is isomorphic to $A_0 \otimes_{\kappa, \iota} L'$. The nilpotent radical $\rad(A_0)$ extends to a nilpotent ideal of $A_0 \otimes_{\kappa, \iota} L'$, and by our choice of $k' \subset L'$ in Section~\ref{subsec:two-coeff-changes}, the finite field centers of all simple factors of $A_0^{\ssimp}$ split completely over $k'$. (Tensoring over $k$ rather than projecting to the factor $\iota$ would simply give the product over all embeddings $\iota$.)

Consequently, every simple left $\overline{C}$-module has the form $V = V_0 \otimes_{k'} L'$ for a finite-dimensional $k'$-vector space $V_0$ equipped with a $\pi_1(U)$-action factoring through a finite quotient. Because $\overline{C}$ is finite over the complete local ring $R/\varpi R$, it is semiperfect, so a class in $K_0(\overline{C})$ is uniquely determined by the $L'$-dimensions of its tensor products with the finitely many simple left $\overline{C}$-modules $V$. By the specialization property recorded in Section~\ref{subsec:perfect-complexes}, tensoring $K_c(E \otimes \sigma)$ with $V$ yields $R\Gamma_c(U_{\Fqb}, E_{\lat} \otimes_k V_0) \otimes_{k'[[t]]} L'$. Because $E$ is unramified everywhere on $X$, the Grothendieck--Ogg--Shafarevich formula applied to $(E_{\lat} \bmod t) \otimes_k V_0$ shows that tensoring with $E_{\lat} \bmod t$ multiplies every Swan conductor at $x \in S$ and the compactly supported Euler characteristic by $n$. Since the Euler characteristic of a perfect complex over $k'[[t]]$ is invariant under passing from the special fiber modulo $t$ to the generic fiber over $L'$, we obtain
\[
  \chi\bigl(K_c(E \otimes \sigma) \otimes_{\overline{C}} V\bigr)
  = n\, \chi\bigl(K_c(\sigma) \otimes_{\overline{C}} V\bigr)
\]
for every simple left $\overline{C}$-module $V$. Hence $[K_c(E \otimes \sigma)] = n [K_c(\sigma)]$ in $K_0(\overline{C})$.
\end{proof}

%======================================================================
\section{Lifting the boundary maps}
\label{sec:lifting-boundary}
%======================================================================

Crucially, we never lift the global characteristic-$\ell$ representation $E$ to characteristic zero. Instead, we show that both $K_c(E \otimes \sigma)$ and $K_o(E \otimes \sigma)$ are concentrated in a single projective degree $1$ over $\overline{C}$, lift only the local Frobenius parameters $E(\Fr_x)$ at the finitely many omitted places $x \in S$ to generic characteristic-zero matrices $Y_x \in \SL_n(\cO_{L'})$, and use these local lifts to lift the boundary complex and Frobenius action over $C$.

Let $V = V_0 \otimes_{k'} L'$ be any simple left $\overline{C}$-module, where $V_0$ is a finite-dimensional $k'$-module with $\pi_1(U)$-action factoring through a finite quotient, as in the proof of Lemma~\ref{lem:eps-factor}. Computing over $k'[[t]]$ and applying flat base change along $k'[[t]] \hookrightarrow L'$ gives
\[
  H^0(U_{\Fqb}, E_{\lat} \otimes_k V_0) \otimes_{k'[[t]]} L'
  = \Hom_{\pi_1(U_{\Fqb})}\bigl(E^\vee \otimes_{k((t))} L',\, V\bigr)
  = 0.
\]
Here the first equality holds because taking $\pi_1(U_{\Fqb})$-invariants commutes with extending scalars from $k'[[t]]$ to $L'$ (any invariant vector over $k'((t))$ has an invariant $k'[[t]]$-multiple, and finite field extension commutes with intersections of subspaces in a finite-dimensional vector space); the vanishing holds because $\pi_1(U_{\Fqb}) \twoheadrightarrow \pi_1(X_{\Fqb})$, so $E^\vee \otimes_{k((t))} L'$ is irreducible with infinite geometric image whereas $V$ has finite image.

Applying Poincar\'e duality to the perfect complex $R\Gamma_c(U_{\Fqb}, E_{\lat} \otimes_k V_0)$ over $k'[[t]]$ gives
\[
  \Hom_{k'[[t]]}\bigl(H^2_c(U_{\Fqb}, E_{\lat} \otimes_k V_0),\, k'[[t]]\bigr)
  \simeq H^0\bigl(U_{\Fqb}, (E_{\lat} \otimes_k V_0)^\vee(1)\bigr),
\]
which vanishes after tensoring with $L'$ by the exact same argument. Hence $H^2_c(U_{\Fqb}, (E \otimes \sigma) \otimes_{\overline{C}} V) = 0$. Moreover, because $U_{\Fqb}$ is a smooth affine nonproper curve, $H^0_c$ and $H^2$ vanish automatically.

Now take the algebraic base change along~\eqref{eq:eq-char-change} of a strict perfect model of $K_c(E_{\lat} \otimes (\sigma \bmod \varpi))$, and split off contractible projective summands in consecutive degrees—namely, projective covers of the images of the differentials modulo $\rad(\overline{C})$—to produce a minimal strict perfect complex $K_{\min}^\bullet$ over $\overline{C}$. Because all differentials of $K_{\min}^\bullet$ vanish modulo $\rad(\overline{C})$, for every simple left $\overline{C}$-module $V$ and every $i \neq 1$ we have
\[
  K_{\min}^i \otimes_{\overline{C}} V = H^i(K_{\min}^\bullet \otimes_{\overline{C}} V) = 0.
\]
By Nakayama's lemma (since $\overline{C}$ is semiperfect), $K_{\min}^i = 0$ for all $i \neq 1$. Thus
\[
  K_c(E \otimes \sigma) \simeq G[-1]
\]
for a single finitely generated projective right $\overline{C}$-module $G$ equipped with a Frobenius automorphism $B \in \Aut_{\overline{C}}(G)$. By the exact same argument, $K_o(E \otimes \sigma)$ is quasi-isomorphic to a single finitely generated projective right $\overline{C}$-module concentrated in degree $1$.

 Let $M^\bullet$ be either strict perfect model over $\overline{C}$ (for $K_c(E \otimes \sigma)$ or $K_o(E \otimes \sigma)$) prior to splitting off contractible summands, and denote by $Z^i$ and $B^i$ its cycles and boundaries in degree $i$. Since every cohomology module $H^i(M^\bullet)$ is projective (zero for $i \neq 1$, and projective for $i = 1$), descending induction on $i$ splits the short exact sequences
\[
  0 \longrightarrow Z^i \longrightarrow M^i \longrightarrow B^{i+1} \longrightarrow 0, \qquad
  0 \longrightarrow B^i \longrightarrow Z^i \longrightarrow H^i(M^\bullet) \longrightarrow 0,
\]
showing that all $Z^i$ and $B^i$ are finitely generated projective right $\overline{C}$-modules. Although the module splittings need not commute with Frobenius, the filtrations $0 \subset B^i \subset Z^i \subset M^i$ are strictly Frobenius-stable. Consequently, in the alternating $K_1$-product $[-\Fr \mid M^\bullet] = \prod_i [-\Fr \mid M^i]^{(-1)^i}$, each boundary term $[-\Fr \mid B^i]$ appears twice with opposite signs in the exponent and cancels, leaving
\[
  [-\Fr \mid M^\bullet] = [-\Fr \mid H^1(M^\bullet)]^{-1}.
\]
The exact same cancellation holds over $\overline{C}[[T]]$ for $1 - T\Fr$ and $1 - T\Fr^{-1}$.

\subsubsection*{Generic local lifts at $S$}
For each place $x \in S$, because $L'$ contains all eigenvalues of $E(\Fr_x) \in \SL_n(k((t)))$, we may conjugate $E(\Fr_x)$ over $L'$ into an upper triangular matrix $U_x \in \SL_n(L')$ (conjugation leaves the spherical Whittaker function $W_x$ unchanged). Choose unit lifts in $\cO_{L'}^\times$ of the first $n - 1$ diagonal entries of $U_x$, and vary each multiplicatively by elements of $1 + \varpi\cO_{L'}$. Writing the resulting diagonal entries as $\alpha_1, \dots, \alpha_{n-1} \in \cO_{L'}^\times$ and setting $\alpha_n = (\alpha_1 \cdots \alpha_{n-1})^{-1} \in \cO_{L'}^\times$, observe that the product of these $n - 1$ cosets of $1 + \varpi\cO_{L'}$ is Zariski dense in $\mathbb{G}_m^{n-1}(\Frac(\cO_{L'}))$. We may therefore choose $\alpha_1, \dots, \alpha_{n-1}$ avoiding the finitely many proper hypersurfaces
\[
  \frac{\alpha_i}{\alpha_j} \in \{1,\, q_x,\, q_x^{-1}\} \qquad (1 \le i \neq j \le n).
\]
Lifting the strictly upper triangular entries of $U_x$ arbitrarily to $\cO_{L'}$ produces a matrix $Y_x \in \SL_n(\cO_{L'})$ satisfying $Y_x \equiv U_x \pmod{\varpi}$ that is diagonalizable over $\Frac(\cO_{L'})$ with pairwise distinct eigenvalues whose ratios avoid $q_x^{\pm 1}$. By Zelevinsky's irreducibility criterion~\cite[\S4.1 and Theorem~9.7(a)]{Zel80}, after any of the complex embeddings constructed in Appendix~\ref{app:comparison}, the unramified principal series representation $\pi_x(Y_x)$ of $\GL_n(F_x)$ is irreducible and generic.

\subsubsection*{Lifting the boundary complex and localization triangle}
For each place $x \in S$, choose a minimal strict perfect model over $C_0$ for the inertia complex of $\sigma$ at one geometric point $\bar{x} \mid x$ (as in Section~\ref{subsec:perfect-complexes}). Because its return Frobenius is a homotopy equivalence of a minimal complex, it is a termwise automorphism. Form the direct sum of $\deg x$ copies of this model indexed cyclically around the orbit above $x$, with Frobenius acting as the identity between successive copies and by the return automorphism on the last step. Extend scalars along $C_0 \to C$, tensor with the free $\cO_{L'}$-module $\cO_{L'}^n$, and insert the local lift $Y_x$ on the last step of the $\deg x$-cycle. Summing over all $x \in S$ yields a two-term complex of finite projective right $C$-modules
\[
  P^\bullet = \bigl[\, P^0 \xrightarrow{\;\partial\;} P^1 \,\bigr]
\]
with Frobenius automorphisms $(F_0, F_1)$ satisfying $F_1 \partial = \partial F_0$. This complex is minimal over $C$ because $\rad(C_0)$ maps into $\rad(C)$ (as seen by reducing modulo $\fm_0$ and using nilpotence of the residual radical). To see clearly that its reduction $\overline{P}^\bullet = P^\bullet \otimes_C \overline{C}$ recovers $P_S(E \otimes \sigma)$ together with Frobenius, note that at every finite quotient level $A_j[t]/(t^r)$, inertia at $x$ acts trivially on the unramified representation $E_r$, so the inertia complex of $E_r \otimes \sigma_j$ at $\bar{x}$ is simply the base change of the inertia complex of $\sigma_j$ tensored with $E_r$, with return Frobenius equal to the tensor product of the two return maps; passing to the limits of Section~\ref{subsec:two-coeff-changes} and conjugating at each $x \in S$ by the chosen $L'$-basis change carrying $E(\Fr_x)$ to $U_x$ identifies $\overline{P}^\bullet$ with $P_S(E \otimes \sigma)$ compatibly with Frobenius.

Writing bars for reduction modulo $\varpi$, the localization triangle of Section~\ref{subsec:perfect-complexes} over $\overline{C}$ takes the form
\[
  \overline{P}^\bullet[-1] \longrightarrow G[-1] \longrightarrow K_o(E \otimes \sigma) \longrightarrow \overline{P}^\bullet,
\]
where the first morphism is represented by a right $\overline{C}$-linear map $a \colon \overline{P}^0 \to G$. For every simple left $\overline{C}$-module $V$, we have $\bar\partial \otimes V = 0$ (by minimality of $\overline{P}^\bullet$) and $H^0(K_o(E \otimes \sigma) \otimes_{\overline{C}} V) = 0$; the long exact sequence in cohomology therefore forces $a \otimes_{\overline{C}} V \colon \overline{P}^0 \otimes_{\overline{C}} V \to G \otimes_{\overline{C}} V$ to be injective for every simple $V$. Putting $J = \rad(\overline{C})$, it follows that $a \bmod J$ is an injection of modules over the semisimple ring $\overline{C}/J$ and hence admits a left inverse $\bar{r} \colon G/GJ \to \overline{P}^0/\overline{P}^0 J$. Composing $\bar{r}$ with $G \twoheadrightarrow G/GJ$ and using projectivity of $G$, lift $\bar{r}$ to a right $\overline{C}$-linear map $r \colon G \to \overline{P}^0$. Then $ra \equiv \id_{\overline{P}^0} \pmod{J}$, so $ra$ is surjective by Nakayama's lemma; because $\overline{P}^0$ is projective, $ra$ splits, and its kernel vanishes modulo $J$, hence is zero by Nakayama's lemma. Thus $ra$ is an automorphism of $\overline{P}^0$. Replacing $r$ by $(ra)^{-1} r$ achieves $ra = \id_{\overline{P}^0}$, yielding a direct-sum splitting
\[
  G = a(\overline{P}^0) \oplus G_1.
\]

By the cone formulation of Section~\ref{subsec:perfect-complexes}, Frobenius compatibility of the localization morphism $a \colon \overline{P}^\bullet[-1] \to G[-1]$ furnishes a right $\overline{C}$-linear map $h \colon \overline{P}^1 \to G$ satisfying
\[
  B a = a \overline{F}_0 + h \bar\partial
\]
(taking the negative of the homotopy, since the differential of $\overline{P}^\bullet[-1]$ is $-\bar\partial$). With the cone convention of Section~\ref{subsec:perfect-complexes}, the differential $\overline{P}^0 \to G \oplus \overline{P}^1$ of $\Cone(a)$ and the Frobenius automorphism on its degree-$1$ term $G \oplus \overline{P}^1$ are given by
\[
  \begin{pmatrix} a \\ \bar\partial \end{pmatrix}, \qquad
  \begin{pmatrix} B & -h \\ 0 & \overline{F}_1 \end{pmatrix}.
\]
Applying the change of coordinates $\diag(1, -1)$ on $G \oplus \overline{P}^1$ replaces $\bar\partial$ by $-\bar\partial$ and $-h$ by $h$.

We now lift this entire structure from $\overline{C}$ to $C$. Since $C$ is $\varpi$-adically complete and $\varpi C \subset \rad(C)$, idempotents lift along $C \twoheadrightarrow \overline{C}$, so we may lift the projective summand $G_1$ to a finite projective right $C$-module $\widetilde{G}_1$ and set
\[
  \widetilde{G} = P^0 \oplus \widetilde{G}_1,
\]
with canonical inclusion $\tilde{a} \colon P^0 \hookrightarrow \widetilde{G}$ lifting $a$. Lift $h \colon \overline{P}^1 \to G$ arbitrarily to a $C$-linear map $\tilde{h} \colon P^1 \to \widetilde{G}$, lift the restriction $B|_{G_1} \colon G_1 \to G$ arbitrarily to a $C$-linear map $\widetilde{G}_1 \to \widetilde{G}$, and define $\widetilde{B} \colon \widetilde{G} \to \widetilde{G}$ on the summand $P^0$ by the formula
\[
  \widetilde{B} \tilde{a} = \tilde{a} F_0 + \tilde{h} \partial.
\]
By construction, $\widetilde{B} \bmod \varpi = B$ is an automorphism modulo $\rad(C)$, so $\widetilde{B}$ is an automorphism of $\widetilde{G}$ by Nakayama's lemma. Setting
\[
  j = \begin{pmatrix} \tilde{a} \\ -\partial \end{pmatrix} \colon P^0 \longrightarrow \widetilde{G} \oplus P^1, \qquad
  \widetilde{\Phi} = \begin{pmatrix} \widetilde{B} & \tilde{h} \\ 0 & F_1 \end{pmatrix} \in \Aut_C(\widetilde{G} \oplus P^1),
\]
we verify directly that $\widetilde{\Phi} j = j F_0$:
\[
  \widetilde{\Phi} j
  = \begin{pmatrix} \widetilde{B} \tilde{a} - \tilde{h}\partial \\ -F_1 \partial \end{pmatrix}
  = \begin{pmatrix} \tilde{a} F_0 \\ -\partial F_0 \end{pmatrix}
  = j F_0,
\]
using $F_1 \partial = \partial F_0$. Because the projection $\widetilde{G} \oplus P^1 \twoheadrightarrow \widetilde{G} \twoheadrightarrow P^0$ is a $C$-linear retraction of $j$, the cokernel $\widetilde{G}' = \coker(j)$ is a finitely generated projective right $C$-module carrying an induced automorphism $\widetilde{B}' \in \Aut_C(\widetilde{G}')$, fitting into an equivariant, module-split short exact sequence of finite projective right $C$-modules with automorphisms:
\begin{equation}
\label{eq:lifted-ses}
  0 \longrightarrow (P^0, F_0) \xrightarrow{\;j\;} (\widetilde{G} \oplus P^1, \widetilde{\Phi}) \longrightarrow (\widetilde{G}', \widetilde{B}') \longrightarrow 0.
\end{equation}

Using the determinant law $D$ of Section~\ref{sec:det-cohom-eps}, define polynomials $P(T) \in R[T]$ and $P'(q^{-1}T^{-1}) \in R[T^{-1}]$ by
\begin{equation}
\label{eq:P-Pprime-def}
  P(T) = D(1 - T \widetilde{B}), \qquad
  P'(q^{-1} T^{-1}) = D\bigl(1 - T^{-1} (\widetilde{B}')^{-1}\bigr).
\end{equation}

Because $K_c(E \otimes \sigma) \simeq G[-1]$ with Frobenius $B = \widetilde{B} \bmod \varpi$, the reduction $\overline{P}(T)$ is precisely $D L_U(E \otimes \sigma, T)$. To identify $\overline{P}'(q^{-1}T^{-1})$, write $\Delta(A) = D(1 - Z A^{-1}) \in (R/\varpi R)[[Z]]$ for any automorphism $A$ of a finite projective right $\overline{C}$-module. Reducing the exact sequence~\eqref{eq:lifted-ses} modulo $\varpi$ and using the upper block triangular form of $\widetilde{\Phi}$ yields
\[
  \Delta(B')
  = \Delta(B)\, \frac{\Delta(\overline{F}_1)}{\Delta(\overline{F}_0)}
  = \Delta\bigl(\Fr \;\big|\; H^1(U_{\Fqb}, E \otimes \sigma)\bigr),
\]
where the second equality is the geometric localization identity $[1 - Z\Fr^{-1} \mid K_o] = [1 - Z\Fr^{-1} \mid K_c][1 - Z\Fr^{-1} \mid P_S]$ of Section~\ref{subsec:perfect-complexes} (using that $K_o(E \otimes \sigma)$ and $K_c(E \otimes \sigma)$ are concentrated in degree $1$, which inverts the $K_1$-classes). Notice that we need no identification of the matrix $B'$ itself with Frobenius on $H^1(U_{\Fqb}, E \otimes \sigma)$ beyond this determinantal identity: changing the homotopy $h$ with $B$ fixed may alter the extension structure of Frobenius on $K_o$, yet leaves both diagonal factors $B$ and $\overline{F}_1$ untouched. Finally, by the Frobenius-equivariant Poincar\'e duality $K_c((E \otimes \sigma)^\vee) \simeq K_o(E \otimes \sigma)^\vee[-2](-1)$ of Section~\ref{subsec:perfect-complexes}, geometric Frobenius on $H^1_c(U_{\Fqb}, (E \otimes \sigma)^\vee)$ is the dual of $q \cdot \Fr^{-1}$ acting on $H^1(U_{\Fqb}, E \otimes \sigma)$. Setting $Z = T^{-1}$ and using $D^{\op}(A^\vee) = D(A)$ therefore identifies
\[
  \overline{P}'(q^{-1} T^{-1})
  = D\bigl(1 - T^{-1} (B')^{-1}\bigr)
  = D^{\op} L_U\bigl((E \otimes \sigma)^\vee, q^{-1} T^{-1}\bigr).
\]

%======================================================================
\section{The automorphic function and the deformation form}
\label{sec:automorphic-fn}
%======================================================================

Assuming Lemma~\ref{lem:U-eq-V} (whose proof is completed in Appendix~\ref{app:comparison}), we now finish the proof of Theorem~\ref{thm:de-jong} and then deduce Corollary~\ref{cor:drinfeld-def}.

\begin{proof}[Proof of Theorem~\ref{thm:de-jong}]
We return to the notation $k$ for the finite field fixed at the end of Section~\ref{subsec:reduction-det}, prior to the auxiliary enlargements of Section~\ref{sec:spectral-tests}. At every place $v \in |X|$, the Schur Laurent polynomials $s_\lambda(E(\Fr_v))$ are symmetric polynomials in the eigenvalues of $E(\Fr_v)$ and therefore lie in $k((t))$. Hence both Whittaker sums $U_g(h)$ and $V_g(h)$ of Section~\ref{sec:whittaker-sums} take values in $k((t))$. For each $g \in \GL_n(\AAbb)$, although the auxiliary coefficient extensions in Sections~\ref{sec:spectral-tests}--\ref{sec:lifting-boundary} may depend on $g$, the equality $\cU(T) = \cV(T)$ of Lemma~\ref{lem:U-eq-V} descends back to $\cM_{k((t))}[T, T^{-1}]$ by injectivity of scalar extension.

Define a function $f \colon \GL_n(\AAbb) \to k((t))$ by
\[
  f(g) = U_g(1) = \sum_{\gamma \in N_{n-1}(F)\backslash \GL_{n-1}(F)} W\bigl(\diag(\gamma, 1) g\bigr).
\]
Comparing the $T^0$-coefficients of $\cU(T) = \cV(T)$ at $h = 1$ gives $f(g) = V_g(1)$ for every $g \in \GL_n(\AAbb)$.

\medskip
\noindent\emph{Automorphy and Hecke eigenfunction property.}
Because $W$ has trivial central character and the additive character $\psi$ is trivial on $F$, the sum $U_g(1)$ is left-invariant under the upper $(n - 1, 1)$-parabolic subgroup $P_{n-1, 1}(F) \subset \GL_n(F)$. On the other hand, using the matrix identity $w_n \diag(\gamma^\iota, 1) = \diag(1, w_{n-1} \gamma^\iota w_{n-1}) w_n$ and reindexing the sum $V_g(1)$ by the bijection $\gamma \mapsto w_{n-1} \gamma^\iota w_{n-1}$ of $N_{n-1}(F)\backslash \GL_{n-1}(F)$, we obtain
\[
  f(g) = V_g(1) = \sum_{\gamma \in N_{n-1}(F)\backslash \GL_{n-1}(F)} W\bigl(\diag(1, \gamma) w_n g\bigr).
\]
For any element $p$ in the lower $(n - 1, 1)$-parabolic subgroup $P_{n-1, 1}^-(F) \subset \GL_n(F)$, the conjugate $w_n p w_n$ lies in the upper $(1, n - 1)$-parabolic subgroup of $\GL_n(F)$, which fixes the displayed sum on the left; thus $f(pg) = f(g)$. Since $P_{n-1, 1}(F)$ and $P_{n-1, 1}^-(F)$ generate $\GL_n(F)$ (for $n \ge 2$), $f$ is left $\GL_n(F)$-invariant. By construction $f$ is also right $\prod_v \GL_n(\cO_v)$-invariant and centrally invariant. Because the sum defining $U_g(1)$ is locally finite (Section~\ref{sec:whittaker-sums}), the spherical Hecke algebra of $\GL_n$ commutes term-by-term with the sum and therefore acts on $f$ via $T_a$ with the exact same eigenvalues as on $W$.

\medskip
\noindent\emph{Nonvanishing.}
Normalize the Haar measure on $\AAbb/F$ to have total volume $1$. Every locally constant function on the profinite abelian group $\AAbb/F$ factors through a finite quotient of $p$-power order; since $p \neq \ell$, character orthogonality holds over $k((t))$. Factoring an element $u \in N_n(\AAbb)$ as
\[
  u = \begin{pmatrix} I_{n-1} & b \\ 0 & 1 \end{pmatrix} \diag(u', 1)
  \qquad (b \in \AAbb^{n-1},\; u' \in N_{n-1}(\AAbb))
\]
and integrating $f(ug)\psi(u)^{-1}$ over $b \in (\AAbb/F)^{n-1}$ multiplies each term $\gamma$ by $\int_{(\AAbb/F)^{n-1}} \psi((e_{n-1}^t \gamma - e_{n-1}^t) b)\, db$, which vanishes unless $e_{n-1}^t \gamma = e_{n-1}^t$. When $n = 2$, this leaves only the trivial coset $\gamma = 1$. When $n > 2$, the surviving cosets in $N_{n-1}(F)\backslash \GL_{n-1}(F)$ are represented uniquely up to $N_{n-2}(F)$ by $\diag(\gamma', 1)$ with $\gamma' \in \GL_{n-2}(F)$. Iterating this Fourier projection $n - 1$ times yields
\[
  \int_{N_n(F)\backslash N_n(\AAbb)} f(ug)\psi(u)^{-1}\, du = W(g).
\]
Choosing $g \in \GL_n(\AAbb)$ to be the inverse conductor translate of $1$ (so $W_v(g_v) = 1$ at every $v \in |X|$) gives $W(g) = 1$, proving that $f \neq 0$.

\medskip
\noindent\emph{Cuspidality.}
Fix an integer $1 \le j \le n - 1$, and let $U_{j, n-j} \subset \GL_n$ be the unipotent radical of the standard upper $(j, n - j)$-parabolic subgroup. Every element of $U_{j, n-j}(\AAbb)$ factors uniquely as
\[
  \begin{pmatrix} I_{n-1} & \tilde{b} \\ 0 & 1 \end{pmatrix} \diag\bigl(u(D), 1\bigr),
  \qquad u(D) = \begin{pmatrix} I_j & D \\ 0 & I_{n-1-j} \end{pmatrix},
\]
where $D \in M_{j \times (n-1-j)}(\AAbb)$ and $\tilde{b} = (b, 0)^t$ with $b \in \AAbb^j$. Put $L_0 = F^j \times \{0\}^{n-1-j} \subset F^{n-1}$. Integrating $f(ug)$ first over $b \in (\AAbb/F)^j$ retains precisely those cosets $\gamma \in N_{n-1}(F)\backslash \GL_{n-1}(F)$ for which the last coordinate of $\gamma L_0$ vanishes, i.e., for which $L \coloneqq \gamma L_0 \subset F^{n-2} \times \{0\}$. When $j = n - 1$, we have $\dim_F L = n - 1 > n - 2$, so no cosets survive and the integral is immediately zero.

Suppose now that $1 \le j \le n - 2$. Group the surviving cosets into right orbits under the subgroup $\{u(D_0) \mid D_0 \in M_{j \times (n-1-j)}(F)\}$. For a representative $\gamma$ of an orbit with stabilizer $H_\gamma$, the orbit sum
\[
  S_\gamma(D) = \sum_{D_0 \bmod H_\gamma} W\bigl(\diag(\gamma u(D_0) u(D), 1) g\bigr)
\]
is well-defined and periodic modulo $M_{j \times (n-1-j)}(F)$, and by the uniform local finiteness of Section~\ref{sec:whittaker-sums} only finitely many terms contribute on a compact fundamental domain of $M_{j \times (n-1-j)}(\AAbb/F)$.

Because $L = \gamma L_0$ is a nonzero subspace of $F^{n-2} \times \{0\}$, there is a largest index $i$ ($1 \le i \le n - 2$) for which some vector $v \in L$ has $i$-th coordinate $v_i = 1$ (and hence every vector in $L$ has $r$-th coordinate $0$ for all $r > i$). Define the rank-$1$ matrix $Q = v e_{i+1}^t \in M_{n-1}(F)$. Since $v \in L$ has entries $0$ in rows $> i$ and $v_i = 1$, $Q$ is strictly upper triangular and its sum of superdiagonal (simple-root) entries equals $Q_{i, i+1} = v_i = 1$. Moreover, $\im Q \subset L$ and $Q(L) = 0$ (because $e_{i+1}^t w = w_{i+1} = 0$ for all $w \in L$). Consequently, $\gamma^{-1} Q \gamma$ maps $F^{n-1}$ into $L_0$ and vanishes on $L_0$, so it has the block form
\[
  \gamma^{-1} Q \gamma = \begin{pmatrix} 0 & D_1 \\ 0 & 0 \end{pmatrix}
\]
for some $D_1 \in M_{j \times (n-1-j)}(F)$. For every $z \in \AAbb$, since $Q^2 = 0$ and $\gamma u(D_0) \gamma^{-1}$ acts trivially on $L$ and fixes $e_{i+1}^t \bmod L^\perp$ (indeed $u(D_0)$ commutes with $\gamma^{-1} Q \gamma$), we have
\[
  \gamma u(D_0) u(D + z D_1) = (I_{n-1} + z Q)\, \gamma u(D_0) u(D).
\]
Because $I_{n-1} + z Q \in N_{n-1}(\AAbb)$ has simple-root sum $z$, the Whittaker transformation law yields $S_\gamma(D + z D_1) = \psi(z) S_\gamma(D)$ for all $z \in \AAbb$. Choosing $z \in \AAbb$ with $\psi(z) \neq 1$ and translating $D$ by $z D_1$ in the integral over $M_{j \times (n-1-j)}(\AAbb/F)$ forces $\int S_\gamma(D)\, dD = 0$. Summing over orbits shows that every constant term of $f$ vanishes, proving that $f$ is cuspidal.

\medskip
\noindent\emph{Boundedness of cuspidal support and finite geometric image.}
Suppose that a rank-$n$ vector bundle $\mathcal{E}$ on $X$ (represented by $g \in \GL_n(\AAbb)$) has a Harder--Narasimhan slope gap strictly exceeding $2g_X - 2$ at rank $j$, giving a subbundle $A \subset \mathcal{E}$ of rank $j$ and quotient $B = \mathcal{E}/A$ with $\mu_{\min}(A) - \mu_{\max}(B) > 2g_X - 2$. By Serre duality, $H^1(X, \sH(B, A)) = 0$. Using left $\GL_n(F)$-invariance, choose the representative $g$ in a rational frame sending the generic fiber of $A$ to the standard $j$-plane $F^j \subset F^n$. In this frame, the local lattices in $U_{j, n-j}(\AAbb) \cap g\bigl(\prod_v \GL_n(\cO_v)\bigr) g^{-1}$ are precisely the local lattices of the vector bundle $\sH(B, A)$, so
\[
  U_{j, n-j}(F)\backslash U_{j, n-j}(\AAbb) \Big/ \Bigl(U_{j, n-j}(\AAbb) \cap g\Bigl(\prod_v \GL_n(\cO_v)\Bigr) g^{-1}\Bigr)
  \simeq H^1\bigl(X, \sH(B, A)\bigr) = 0.
\]
Thus $U_{j, n-j}(\AAbb) = U_{j, n-j}(F) \cdot \bigl(U_{j, n-j}(\AAbb) \cap g(\prod_v \GL_n(\cO_v)) g^{-1}\bigr)$, so $u \mapsto f(ug)$ is constant on $U_{j, n-j}(\AAbb)$ and the $(j, n - j)$-constant term of $f$ at $g$ equals $f(g)$ itself. Cuspidality of $f$ therefore forces $f(g) = 0$. (At level $N$, the exact same argument replaces $\sH(B, A)$ by $\sH(B, A)(-N)$, yielding the slope-gap bound $2g_X - 2 + \deg N$.)

Modulo a central period of nonzero degree, the degree of a bundle $\mathcal{E}$—and hence all of its Harder--Narasimhan slopes—lie in a fixed bounded interval on the support of any cuspidal function. For bundles $D$ of rank $r$ with bounded degree and bounded slopes (in particular, bounded $\mu_{\min}(D)$), fix a closed point $x \in |X|$ and choose a uniform integer $m \ge 1$ such that $\mu_{\min}(D((m - 1)x)) > 2g_X - 2$. By Serre duality, $H^1(X, D((m-1)x)) = 0$, so global sections of $D(mx)$ span the fiber $D(mx)|_x$. Selecting $r$ global sections linearly independent at $x$ yields an injection $\cO_X^r \hookrightarrow D(mx)$ with torsion cokernel supported on the effective determinant divisor $A$ of degree $\deg D(mx)$, whence $\cO_X^r \subset D(mx) \subset \cO_X(A)^r$. Since $\deg A$ is bounded, there are only finitely many choices for the effective divisor $A$, hence only finitely many intermediate bundles $D$ and level structures along $N$. This simultaneously proves the finite-support boundedness of cusp forms used in Section~\ref{sec:spectral-tests} and shows that our nonzero cuspidal function $f$ has finite support on $\GL_n(F)\backslash \GL_n(\AAbb) / \bigl(\AAbb^\times \prod_v \GL_n(\cO_v)\bigr)$.

Therefore, the $k$-linear span $V_f \subset k((t))$ of all values $\{f(g) \mid g \in \GL_n(\AAbb)\}$ is nonzero and finite-dimensional over $k$. At every place $v \in |X|$, the first spherical Hecke operator—given by the characteristic function of $\GL_n(\cO_v)\diag(\pi_v, 1, \dots, 1)\GL_n(\cO_v)$—acts on $f$ as a finite sum of right translates (hence maps $V_f$ into $V_f$), while its eigenvalue on $W$ (and hence on $f$) is $q_v^{(n-1)/2} \tr E(\Fr_v)$ with $q_v^{(n-1)/2} \in k^\times$. It follows that the multiplier subring
\[
  k_f = \bigl\{a \in k((t)) \;\big|\; a V_f \subseteq V_f\bigr\} \subset k((t))
\]
embeds into $\End_k(V_f)$ and is therefore a finite subfield of $k((t))$ containing $\tr E(\Fr_v)$ for every $v \in |X|$. By Chebotarev density and continuity of $\tr E$, we have $\tr E(\gamma) \in k_f$ for all $\gamma \in \pi_1(X)$.

Finally, because $E$ is absolutely irreducible on $\pi_1(X_{\Fqb})$, Burnside's theorem gives elements $\gamma_1, \dots, \gamma_{n^2} \in \pi_1(X_{\Fqb})$ whose images $E(\gamma_1), \dots, E(\gamma_{n^2})$ form a $k((t))$-basis of $M_n(k((t)))$. Because the bilinear trace pairing $(A, B) \mapsto \tr(AB)$ on $M_n$ is nondegenerate in every characteristic ($\tr(A E_{ij}) = A_{ji}$), the map
\[
  E\bigl(\pi_1(X_{\Fqb})\bigr) \longrightarrow k_f^{n^2}, \qquad
  E(\gamma) \longmapsto \bigl(\tr E(\gamma \gamma_i)\bigr)_{i=1}^{n^2}
\]
is injective. Since $k_f^{n^2}$ is finite, $E(\pi_1(X_{\Fqb}))$ is finite, contradicting our assumption that $E$ has infinite geometric image. This completes the proof of Theorem~\ref{thm:de-jong}.
\end{proof}

%----------------------------------------------------------------------
\subsection{Proof of Corollary~\ref{cor:drinfeld-def}}
\label{subsec:proof-cor-1.2}
%----------------------------------------------------------------------

We now deduce Drinfeld's deformation form of de Jong's conjecture from Theorem~\ref{thm:de-jong}.

\begin{proof}[Proof of Corollary~\ref{cor:drinfeld-def}]
\emph{Step 1: Smooth curves.}
Suppose first that $Y$ is a smooth (possibly affine) geometrically connected curve over $\Fq$, with smooth projective completion $\overline{Y}$. Because $\rho_0|_{\pi_1(Y_{\Fqb})}$ is absolutely irreducible over $k$, Burnside's theorem provides elements $\gamma_1, \dots, \gamma_{n^2} \in \pi_1(Y_{\Fqb})$ whose reductions $\rho_0(\gamma_i)$ form a $k$-basis of $M_n(k)$. By Nakayama's lemma, the lifts $\rho_t(\gamma_i)$ form a $k[[t]]$-basis of $M_n(k[[t]])$, and therefore a $k((t))$-basis of $M_n(k((t)))$. Hence $\rho_t$, viewed over $k((t))$, is absolutely irreducible on $\pi_1(Y_{\Fqb})$.

Consider any boundary point $x \in \overline{Y} \setminus Y$, with inertia group $I_x$ and wild inertia group $P_x \subset I_x$. Let $I_0 \subset I_x$ be the preimage of the pro-$\ell$ reduction kernel $\ker(\GL_n(k[[t]]) \twoheadrightarrow \GL_n(k))$. Since $P_x$ is a pro-$p$ group and $p \neq \ell$, we have $\rho_t(I_0 \cap P_x) = \{1\}$, so $\rho_t(I_0)$ is a quotient of the tame inertia group $\prod_{\ell' \neq p} \ZZ_{\ell'}(1)$ that is also pro-$\ell$, hence procyclic pro-$\ell$. Let $A \in \GL_n(k[[t]])$ be the image of a topological generator of $\rho_t(I_0)$. Conjugation by an arithmetic Frobenius lift at $x$ sends $A$ to $A^{q_x}$, so the finite multiset of eigenvalues of $A$ is closed under raising to the $q_x$-th power; thus every eigenvalue of $A$ is a root of unity. Raising $A$ to a suitable positive power yields a unipotent matrix in $\GL_n(k[[t]])$, which has finite $\ell$-power order because $\operatorname{char}(k[[t]]) = \ell$. Since $[I_x : I_0] < \infty$, the image $\rho_t(I_x)$ is finite for every $x \in \overline{Y} \setminus Y$.

Choose an open normal subgroup of the profinite group $\rho_t(\pi_1(Y))$ that avoids all nontrivial elements of the finitely many finite subgroups $\rho_t(I_x)$ ($x \in \overline{Y} \setminus Y$). This cuts out a connected finite étale Galois cover $Y' \to Y$ (over its full constant field) on which $\rho_t$ is unramified at every boundary point and thus extends continuously to the smooth projective completion $\overline{Y}'$. Applying the socle argument of Section~\ref{subsec:reduction-det}, Lemma~\ref{lem:arith-ext-local}, and Theorem~\ref{thm:de-jong} on $\overline{Y}'$ to each simple geometric constituent shows that $\rho_t(\pi_1(Y_{\Fqb}))$ is finite. Consequently, every element of $\rho_t(\pi_1(Y_{\Fqb}))$ has finite order, so its eigenvalues lie in $\Flb$; hence
\[
  \tr \rho_t(\gamma) \in k[[t]] \cap \Flb = k,
\]
which implies $\tr \rho_t(\gamma) = \tr \rho_0(\gamma)$ for all $\gamma \in \pi_1(Y_{\Fqb})$.

\medskip
\noindent\emph{Step 2: General geometrically integral normal varieties.}
Let $Y/\Fq$ be an arbitrary geometrically integral normal variety (the case $\dim Y = 0$ is trivial). Choose a smooth dense affine open subscheme $U \subset Y$; because $Y$ is normal, the natural homomorphism $\pi_1(U_{\Fqb}) \twoheadrightarrow \pi_1(Y_{\Fqb})$ is surjective.

Fix an integer $r \ge 1$, and let $V_r \to U_{\Fqb}$ be the connected finite étale Galois cover cut out by the finite-image representation $\rho_t|_{\pi_1(U_{\Fqb})} \bmod t^r$. Embed $U_{\Fqb}$ as a locally closed subscheme of a projective space $\mathbb{P}^N_{\Fqb}$. Because all nonempty fibers of the composite $V_r \to U_{\Fqb} \hookrightarrow \mathbb{P}^N_{\Fqb}$ have dimension $0$, intersecting $U_{\Fqb}$ successively with $\dim U - 1$ general hyperplanes—invoking the smooth Bertini theorem on $U_{\Fqb}$ together with the Bertini irreducibility theorem for morphisms of Poonen and Slavov~\cite[Theorem~1.5]{PS} on $V_r \to U_{\Fqb}$—yields a smooth connected curve $C \subset U_{\Fqb}$ whose preimage in $V_r$ remains connected. Descend $C \hookrightarrow U_{\Fqb}$ to a smooth geometrically connected curve $C_0 \hookrightarrow U_{\FF_{q^s}}$ over some finite extension $\FF_{q^s}/\Fq$. Because the preimage of $C$ in $V_r$ is connected, $\pi_1(C)$ surjects onto the monodromy group of $\rho_t|_{\pi_1(U_{\Fqb})} \bmod t^r$; in particular, $\rho_0|_{\pi_1(C)}$ remains absolutely irreducible. Applying Step~1 to $C_0$ yields $\tr \rho_t(\gamma) \equiv \tr \rho_0(\gamma) \pmod{t^r}$ for every $\gamma \in \pi_1(U_{\Fqb})$. Letting $r \to \infty$ and using $\pi_1(U_{\Fqb}) \twoheadrightarrow \pi_1(Y_{\Fqb})$, we obtain
\[
  \tr \rho_t(\gamma) = \tr \rho_0(\gamma) \qquad \text{for all } \gamma \in \pi_1(Y_{\Fqb}).
\]

\medskip
\noindent\emph{Step 3: Conjugation over $k[[t]]$.}
Choose elements $\gamma_1, \dots, \gamma_{n^2} \in \pi_1(Y_{\Fqb})$ such that $A_i = \rho_0(\gamma_i)$ ($1 \le i \le n^2$) form a $k$-basis of $M_n(k)$, and put $B_i = \rho_t(\gamma_i) \in M_n(k[[t]])$. Because the trace pairing on $M_n(k)$ is nondegenerate in every characteristic, the Gram matrix $(\tr(A_i A_j))_{i,j}$ is invertible over $k$. By Step~2, $\tr(B_i B_j) = \tr(\rho_t(\gamma_i \gamma_j)) = \tr(\rho_0(\gamma_i \gamma_j)) = \tr(A_i A_j)$, so the Gram matrix of $(B_i)_i$ coincides with that of $(A_i)_i$ and is invertible over $k[[t]]$; in particular, $B_1, \dots, B_{n^2}$ form a $k[[t]]$-basis of $M_n(k[[t]])$.

Define the $k[[t]]$-linear isomorphism $\phi \colon M_n(k[[t]]) \xrightarrow{\sim} M_n(k[[t]])$ by $\phi(A_i) = B_i$ ($1 \le i \le n^2$). For any $\gamma \in \pi_1(Y_{\Fqb})$, writing $\rho_0(\gamma) = \sum_i c_i A_i$ with $c_i \in k$, we have for every $1 \le j \le n^2$:
\[
  \tr\bigl(\phi(\rho_0(\gamma)) B_j\bigr)
  = \sum_i c_i \tr(B_i B_j)
  = \sum_i c_i \tr(A_i A_j)
  = \tr\bigl(\rho_0(\gamma) A_j\bigr)
  = \tr\bigl(\rho_t(\gamma) B_j\bigr).
\]
By nondegeneracy of the trace pairing on $M_n(k[[t]])$, this forces $\phi(\rho_0(\gamma)) = \rho_t(\gamma)$ for every $\gamma \in \pi_1(Y_{\Fqb})$. Applying this identity to $\gamma = \gamma_i \gamma_j$ gives $\phi(A_i A_j) = B_i B_j = \phi(A_i)\phi(A_j)$, so $\phi$ is a $k[[t]]$-algebra automorphism of $M_n(k[[t]])$ reducing to the identity modulo $t$.

Finally, let $E_{ij}$ ($1 \le i, j \le n$) be the standard matrix units of $M_n(k[[t]])$, put $E'_{ij} = \phi(E_{ij})$, and form the matrix $g \in M_n(k[[t]])$ whose $i$-th column is $E'_{i1} e_1$ (where $e_1$ is the first standard basis vector). Since $E'_{i1} \equiv E_{i1} \pmod{t}$, the $i$-th column of $g$ is congruent to $e_i \pmod{t}$, so $g \equiv I_n \pmod{t}$ and hence $g \in \GL_n(k[[t]])$. For every $1 \le i, j, m \le n$, the $m$-th column of $E'_{ij} g$ is $E'_{ij} E'_{m1} e_1 = \delta_{jm} E'_{i1} e_1$, which coincides with the $m$-th column of $g E_{ij}$. Thus $E'_{ij} = g E_{ij} g^{-1}$, i.e., $\phi(X) = g X g^{-1}$ for all $X \in M_n(k[[t]])$. In particular, $\rho_t(\gamma) = g \rho_0(\gamma) g^{-1}$ for all $\gamma \in \pi_1(Y_{\Fqb})$.
\end{proof}

%======================================================================
\appendix
\section{Comparison in characteristic zero and descent}
\label{app:comparison}
%======================================================================

In this appendix we complete the proof of Lemma~\ref{lem:U-eq-V} by comparing the characteristic-zero lifted series over every completed test ring $B_\tau$ via complex Rankin--Selberg integrals, and then descending modulo $\varpi$ across all maximal ideals of $H/\varpi H$.

\begin{proof}[Proof of Lemma~\ref{lem:U-eq-V}]
Let $\cJ_Y(T)$ and $\cJ_Y^\vee(T)$ denote the lifted seeded series with $\cO_{L'}$-coefficients defined at the places $x \in S$ by the generic local Frobenius lifts $Y_x \in \SL_n(\cO_{L'})$ constructed in Section~\ref{sec:lifting-boundary}. Viewing their coefficients inside $\cM_{\cO} \otimes_H R$ via the natural map $\cM_{\cO_{L'}} = \cM_{\cO} \otimes_{\cO} \cO_{L'} \to \cM_{\cO} \otimes_H R$, we claim that both sides of the identity
\begin{equation}
\label{eq:char0-identity}
  P(T)\, \cJ_Y(T) = b\, P'(q^{-1} T^{-1})\, \cJ_Y^\vee(T),
  \qquad b = \frac{D(-\widetilde{B})}{\bigl(D e_U(\sigma)\bigr)^n} \in R^\times,
\end{equation}
are Laurent polynomials in $(\cM_{\cO} \otimes_H R)[T, T^{-1}]$ and are equal.

\medskip
\noindent\emph{Step 1: Reduction to each test fraction field $K_\tau$.}
By the injection~\eqref{eq:R-B-injections}, we may test~\eqref{eq:char0-identity} coefficientwise after mapping into each completed test ring $B_\tau = \cO_{L'}[[w_1, \dots, w_a]]$ and passing to its fraction field $K_\tau = \Frac(B_\tau)$. Fix one test ring $B_\tau$ above $R$, and tensor the lifted equivariant short exact sequence~\eqref{eq:lifted-ses} over $C$ with the column module of $\sigma_\tau$ over $K_\tau$. Retaining the same notation for the resulting $K_\tau$-vector spaces and linear operators, set $N = \dim_{K_\tau} \widetilde{G}$.

Since $C$ is $\varpi$-adically complete and $\varpi C \subset \rad(C)$, idempotent lifting gives an isomorphism $K_0(C) \xrightarrow{\sim} K_0(\overline{C})$. By Lemma~\ref{lem:eps-factor} and $K_c(E \otimes \sigma) \simeq G[-1]$, we have $-[\widetilde{G}] = n [K_c(\sigma) \otimes_{C_0} C]$ in $K_0(C)$. Evaluating this identity on the column module of $\sigma_\tau$ yields
\[
  N = \dim_{K_\tau} \widetilde{G} = -n\, \chi_c(U_{\Fqb}, \sigma_\tau).
\]
Furthermore, the boundary complex $P^\bullet = [P^0 \xrightarrow{\partial} P^1]$ has Euler characteristic $0$ by the two-term tame inertia model of Section~\ref{subsec:perfect-complexes}, so $\dim_{K_\tau} P^0 = \dim_{K_\tau} P^1$, and hence~\eqref{eq:lifted-ses} implies $\dim_{K_\tau} \widetilde{G}' = N$ as well.

Taking characteristic polynomials in $T^{-1}$ along the exact sequence~\eqref{eq:lifted-ses} (and using the upper block triangular form of $\widetilde{\Phi}$) gives
\[
  \det(1 - T^{-1} \widetilde{B}^{-1})\, \det(1 - T^{-1} F_1^{-1})
  = \det(1 - T^{-1} F_0^{-1})\, \det\bigl(1 - T^{-1} (\widetilde{B}')^{-1}\bigr).
\]
Factoring $1 - T\widetilde{B} = (-T\widetilde{B})(1 - T^{-1}\widetilde{B}^{-1})$ and cancelling the common factor on $\im \partial \simeq P^0 / \ker \partial$ (since $F_1 \partial = \partial F_0$), we obtain
\begin{equation}
\label{eq:P-ratio}
  \frac{P(T)}{P'(q^{-1} T^{-1})}
  = \det(-\widetilde{B})\, T^N\, R_Y(T), \qquad
  R_Y(T) = \frac{\det(1 - T^{-1} F_0^{-1} \mid \ker \partial)}{\det(1 - T^{-1} F_1^{-1} \mid \coker \partial)}.
\end{equation}

\medskip
\noindent\emph{Step 2: The choice of complex embedding $K_\tau \hookrightarrow \CC$.}
Let $\lambda \colon \Qlb \xrightarrow{\sim} \CC$ be the field isomorphism of~\cite[p.~153]{Laf02} used to attach the inducing $\ell$-adic systems of Section~\ref{sec:det-cohom-eps} to the cuspidal eigenforms, compatible with our two fixed embeddings $\Qb \hookrightarrow \CC$ and $\Qb \hookrightarrow \Qlb$ of Section~\ref{subsec:reduction-det}.

First let us verify that under our conventions for $T_a$ and geometric Frobenius, the normalized Satake parameters $\alpha_1, \dots, \alpha_r$ of a generic unramified representation $\pi_x$ of $\GL_r(F_x)$ are the inverses of Lafforgue's Hecke parameters $z_i(\pi_x)$ of~\cite[Lemma~B.1(i)]{Laf02}. For $r > 1$, pair the normalized spherical Whittaker function of $\pi_x$ with that of the normalized parabolic induction of $r - 1$ trivial characters on $\GL_{r-1}(F_x)$, using an additive character of conductor $\cO_x$. Because equal singleton Zelevinsky segments are unlinked, this induced representation is irreducible and generic~\cite[\S4.1 and Theorem~9.7(a)]{Zel80}. Starting from the trivial character in rank $1$, assume by induction on $r$ that all Hecke parameters of this rank-$(r-1)$ induction equal $1$. Comparing the Cauchy-identity computation in Section~\ref{subsec:unram-factors} with~\cite[Lemma~B.1(i) and Th\'eor\`eme~B.8(iii)]{Laf02} yields, with $Z = T^{\deg x}$,
\[
  \prod_{i=1}^r (1 - \alpha_i Z)^{r-1}
  = \prod_{i=1}^r \bigl(1 - z_i(\pi_x)^{-1} Z\bigr)^{r-1}.
\]
Because both polynomials inside the $(r-1)$-th power have constant term $1$ in characteristic zero, their roots agree, proving $\{\alpha_i\} = \{z_i(\pi_x)^{-1}\}$. For an arbitrary unramified character in rank $1$, pair it in the second slot against the normalized induction of two trivial characters in the first slot to obtain the same identification.

Now consider all polynomials
\[
  \det(1 - Z \Fr_x \mid V^{I_x}) \quad (x \in S), \qquad
  \det\bigl(1 - Z \Fr \mid H^j_c(U_{\Fqb}, V)\bigr), \qquad
  \det\bigl(1 - Z \Fr \mid H^j(U_{\Fqb}, V)\bigr)
\]
as $V$ ranges over the untwisted inducing $\ell$-adic systems of $\tau$ and their duals. By our choice of stable $\cO$-lattices in Section~\ref{sec:spectral-tests}, all coefficients of these polynomials belong to $\Frac(\cO)$. Let $F_* \subset \Frac(\cO)$ be the countable subfield generated by all these coefficients together with all algebraic numbers in $\Frac(\cO)$.

Extend $\lambda|_{F_*}$ to a complex embedding of the countable subfield of $\Frac(\cO_{L'})$ generated over $F_*$ by the matrix entries of all $Y_x$ ($x \in S$) and the coefficients of the clearing denominators $d_\tau \in L_\tau$ from Lemma~\ref{lem:integral-sep}. Because $z_i = \zeta_i + w_i$ ($1 \le i \le a$) are algebraically independent over $\Frac(\cO_{L'})$, we choose their images in $\CC$ to be algebraically independent over the image of this countable subfield, lying in a chamber of absolute convergence of the Eisenstein series $\Eis(s, z)$ (for the full Levi $P = \GL_{n-1}$ there is no chamber condition) and avoiding every local reducibility locus of the induced representation $\tau_v$ at every place $v \in |X|$. Let us verify that such a choice is possible: by~\cite[Th\'eor\`eme~VI.10(i)]{Laf02}, every local component of each inducing cuspidal automorphic representation is tempered and therefore generic~\cite[\S9.4, p.~458, before Proposition~9.4]{JPSS83}, so by~\cite[Theorem~9.7]{Zel80} the Zelevinsky segments within each block are pairwise unlinked. Linkage between segments in two distinct blocks $i \neq j$ at a place $v \in |X|$ forces $(z_i/z_j)^{\deg v}$ to satisfy one of finitely many algebraic equations (determined by the central characters of the supercuspidal supports). Thus across all places $v \in |X|$, only a countable union of proper algebraic hypersurfaces is excluded; by Baire's category theorem on the open convergence chamber, a suitable tuple of algebraically independent complex numbers exists. Finally, since $|K_\tau| = \fc$ and $\CC$ has transcendence degree $\fc$ over any countable subfield, extending by a transcendence basis produces a field embedding $K_\tau \hookrightarrow \CC$ agreeing with $\lambda$ on all coefficients of the preceding untwisted $L$-polynomials.

Using this embedding $K_\tau \hookrightarrow \CC$, let $L_S(Y, \tau, T)$ be the product over $x \in S$ of the local Rankin--Selberg $L$-factors $L(s, \pi_x(Y_x) \times \tau_x)$ (with $T = q^{-s}$), and let $L_S^\vee(Y, \tau, q^{-1} T^{-1})$ be the contragredient product $L(1 - s, \pi_x(Y_x)^\vee \times \tau_x^\vee)$. For any untwisted inducing system $V$, taking prime-to-$\ell$ inertia invariants and computing the remaining procyclic tame cohomology gives $H^1(I_x, V)^\vee \simeq H^0(I_x, V^\vee(1))$. On a cycle of length $\deg x$ with return map $F_{\ret}$, we have $\det(1 - T F_{\cycle}) = \det(1 - T^{\deg x} F_{\ret})$. Combining local Langlands compatibility for the inducing cusp forms~\cite[Th\'eor\`eme~VI.9(ii)]{Laf02} (paired with the trivial rank-$1$ character) with multiplicativity of local Rankin--Selberg $L$-factors for generic parabolically induced representations~\cite[\S8.4, Proposition~9.4, and Theorem~9.5]{JPSS83}, \cite[Th\'eor\`eme~B.5(i)]{Laf02}—for both the systems and their duals—yields
\begin{align*}
  L_S(Y, \tau, T)^{-1} &= \det(1 - T F_0 \mid \ker \partial), \\
  L_S^\vee(Y, \tau, q^{-1} T^{-1})^{-1} &= \det(1 - T^{-1} F_1^{-1} \mid \coker \partial).
\end{align*}
Indeed, on the $i$-th block an eigenvalue $\alpha$ of $Y_x$ scales the untwisted return map by $\alpha z_i^{\deg x}$, and in the dual factor at $x$ we use $(q^{-1} T^{-1})^{\deg x} q_x = T^{-\deg x}$ on the dual of the return map on $H^1(I_x, -)$. In particular, both local $L$-products are defined over $K_\tau$.

Moreover, from $\widetilde{B} \tilde{a} = \tilde{a} F_0 + \tilde{h}\partial$, the injection $\tilde{a}$ embeds $(\ker \partial, F_0)$ equivariantly as a subspace of $(\widetilde{G}, \widetilde{B})$, while the projection $\widetilde{G} \oplus P^1 \twoheadrightarrow P^1 \twoheadrightarrow \coker \partial$ vanishes on $\im j$ and induces an equivariant surjection $(\widetilde{G}', \widetilde{B}') \twoheadrightarrow (\coker \partial, F_1)$. Consequently, $\det(1 - T F_0 \mid \ker \partial)$ divides $P(T)$ in $K_\tau[T]$ and $\det(1 - T^{-1} F_1^{-1} \mid \coker \partial)$ divides $P'(q^{-1}T^{-1})$ in $K_\tau[T^{-1}]$, i.e.,
\begin{equation}
\label{eq:poly-div}
  P(T)\, L_S(Y, \tau, T) \in K_\tau[T], \qquad
  P'(q^{-1} T^{-1})\, L_S^\vee(Y, \tau, q^{-1} T^{-1}) \in K_\tau[T^{-1}].
\end{equation}

\medskip
\noindent\emph{Step 3: Local Rankin--Selberg integrals over $\CC$.}
Fix one coordinate of the test family $\tau$ in~\eqref{eq:R-B-injections}, and let $j_Y \in B_\tau((T))$ and $j_Y^\vee \in B_\tau((T^{-1}))$ denote the paired series of $\cJ_Y$ and $\cJ_Y^\vee$ multiplied by the clearing denominator $d_\tau(z) \in L_\tau$ from Lemma~\ref{lem:integral-sep}. For any degree coefficient $\sum_D c_D \delta_D$ of $\cJ_Y$ or $\cJ_Y^\vee$, the cleared pairing is the finite sum
\[
  d_\tau(z) \sum_D c_D r_D(z), \qquad c_D \in \cO_{L'},\quad r_D(z) \in E_0(z_1, \dots, z_a),\quad d_\tau(z) \in L_\tau.
\]
Notice that the coefficients $c_D$ belong to the countable subfield of $\Frac(\cO_{L'})$ generated by the entries of the $Y_x$ ($x \in S$) and the algebraic number data (since the diagonal Whittaker values are Schur Laurent polynomials times powers of $\sqrt{q}$, and only finitely many terms contribute at each point). Hence our embedding $K_\tau \hookrightarrow \CC$ transports only finite algebraic expressions in every degree coefficient, identifying the image of each coefficient with $d_\tau(z)$ times the Haar integral pairing against $\varphi = \Eis(s, z)$ (or the twisted cusp form when $P = \GL_{n-1}$). By our choice of embedding in Step~2 and our choice of $Y_x$ in Section~\ref{sec:lifting-boundary}, every local component $\tau_v$ ($v \in |X|$) and every $\pi_x(Y_x)$ ($x \in S$) is irreducible and generic.

Unfolding a degree-$d$ coefficient of $\cJ_Y$ against $\varphi$ produces the global Whittaker coefficient
\[
  W_\varphi(h) = \int_{N_{n-1}(F)\backslash N_{n-1}(\AAbb)} \varphi(uh) \psi(u)\, du.
\]
By local uniqueness of Whittaker functionals~\cite[Theorem~5.16]{BZ76}, normalizing spherical Whittaker functions $W_{\tau, v}$ (for character $\psi_v^{-1}$) off $S$ to take the value $1$ at the identity yields a factorization
\[
  W_\varphi(h) = c_S \prod_{v \in |X|} W_{\tau, v}(h_v)
\]
on every pure tensor section $s$, for a constant $c_S \in \CC$ (which may be $0$). Indeed, in the convergence chamber the Eisenstein map intertwines right translations; freezing all but finitely many spherical places and applying uniqueness successively in each remaining variable yields this factorization, and the normalizations $W_{\tau, v}(1) = 1$ make the scalar $c_S$ compatible as the finite set of places grows.

For the dual series $\cJ_Y^\vee$, substituting $h \mapsto h^\iota$ transforms the global weight $q^{d(h)/2} T^{d(h)}$ into $q^{d(h)/2} (q^{-1} T^{-1})^{d(h)}$ and yields the Whittaker integral
\[
  \int_{N_{n-1}(F)\backslash N_{n-1}(\AAbb)} \varphi(u^\iota h^\iota) \psi(u)^{-1}\, du.
\]
Changing variables via $u' = w_{n-1} u^\iota w_{n-1}$ preserves Haar measure, inverts $\psi$, and by left $\GL_{n-1}(F)$-invariance of $\varphi$ identifies this integral with $W_\varphi(w_{n-1} h^\iota)$, with the exact same scalar $c_S$.

At every place $v \notin S$, the seed functions $\eta_v$ and $\eta_v^\vee$ pair against $W_{\tau, v}$ to $1$. Setting $T = q^{-s}$, the two paired series $j_Y$ and $j_Y^\vee$ for a pure tensor section are the formal expansions at $T = 0$ and $T = \infty$, respectively, of $d_\tau(z) c_S$ times the products over $x \in S$ of the local Rankin--Selberg integrals
\[
  Z_x(s) = \int_{N_{n-1}(F_x)\backslash \GL_{n-1}(F_x)} W_{x, g}\bigl(\diag(h, 1)\bigr)\, W_{\tau, x}(h)\, |\det h|_x^{s - 1/2}\, dh
\]
and the dual local integrals $Z_x^\vee(1 - s)$ formed using $W_{x, g}(w_n \diag(h^\iota, 1))$ and $W_{\tau, x}(w_{n-1} h^\iota)$ at $1 - s$. (Indeed, by Section~\ref{sec:whittaker-sums}, the restrictions of the rank-$n$ Whittaker functions have one-sided degree bounds and compact support modulo $N_{n-1}(F_x)$ in each degree, so each coefficient of the product expansion at $0$ or $\infty$ is a finite sum.) By~\cite[Theorem~2.7(i),(ii)]{JPSS83} and~\cite[pp.~176--177]{CPS94}, the ratios $j_Y / L_S(Y, \tau, T)$ and $j_Y^\vee / L_S^\vee(Y, \tau, q^{-1}T^{-1})$ are Laurent polynomials in $T$ (also for finite sums of pure tensors; note that negative powers of $T$ can indeed occur: for example, in ranks $2$ and $1$ with trivial second character, right translation of the first Whittaker function by $\diag(\pi_x, 1)$ multiplies $Z_x(s)$ by $q_x^{-1/2} T^{-\deg x}$ by change of variables). Combining this with the polynomial divisibilities~\eqref{eq:poly-div}, both sides of~\eqref{eq:char0-identity} are Laurent polynomials in $T$ in every test, so they may be compared as rational functions of $T$.

\medskip
\noindent\emph{Step 4: Matching the multiplier.}
By~\eqref{eq:P-ratio} and the definition of $b$ in~\eqref{eq:char0-identity}, the identity~\eqref{eq:char0-identity} reduces in our test to the rational-function identity
\begin{equation}
\label{eq:reduced-test}
  j_Y^\vee = e_U(\sigma_\tau)^n\, T^N\, R_Y(T)\, j_Y.
\end{equation}
Write $\gamma_x = \varepsilon_x L_x^\vee / L_x$ for the local Rankin--Selberg gamma factor of~\cite[(3.1), (2)]{JPSS83}. By the local functional equation~\cite[Theorem~2.7(iii), (2)]{JPSS83}, \cite[Th\'eor\`eme~B.8(ii)]{Laf02} (with $r = n$, $t = n - 1$, and $j = k = 0$ in the notation of~\cite{JPSS83}, so $w_{r, t} = 1$; note that in~\cite[pp.~176--177]{CPS94} the sign $\omega_{\tau_x}(-1)^{n-1}$ is absorbed into $\gamma$), we have at every $x \in S$:
\[
  Z_x^\vee(1 - s) = \omega_{\tau_x}(-1)^{n-1}\, \gamma_x\bigl(s, \pi_x(Y_x) \times \tau_x, \psi_x\bigr)\, Z_x(s).
\]
Multiplying over all $x \in S$ (on each pure tensor and then summing linearly, without ever dividing by a local integral or by $c_S$, while keeping the common factor $d_\tau(z)$ on both sides) and using $\prod_{x \in S} \omega_{\tau_x}(-1)^{n-1} = 1$ (since the central character $\omega_\tau$ is automorphic and unramified outside $S$), we obtain
\[
  j_Y^\vee = \left(\prod_{x \in S} \gamma_x\bigl(s, \pi_x(Y_x) \times \tau_x, \psi_x\bigr)\right) j_Y.
\]

It remains to verify that $\prod_{x \in S} \gamma_x(s, \pi_x(Y_x) \times \tau_x, \psi_x) = e_U(\sigma_\tau)^n\, T^N\, R_Y(T)$. First evaluate this product at the trivial tuple $\mathbf{1}_n = (1, \dots, 1)$ (where $\pi_x(\mathbf{1}_n)$ is the normalized induction of $n$ trivial characters, which is generic because equal singleton segments are unlinked). Write $L^S$ for the partial global $L$-product away from $S$. By multiplicativity of local gamma factors~\cite[\S2.12 and Theorem~3.1(i)]{JPSS83}, local-global compatibility for each untwisted inducing cusp form~\cite[Th\'eor\`eme~VI.9(ii)]{Laf02} (paired with the trivial rank-$1$ character), and Lafforgue's global functional equation, product formula, and triviality of unramified local epsilon factors away from $S$~\cite[Th\'eor\`eme~VI.6, Lemme~VI.7(i), and Th\'eor\`eme~VI.8]{Laf02} (substituting $z_i T$ in the $i$-th block and taking the product), we obtain
\[
  \prod_{x \in S} \gamma_x\bigl(s, \pi_x(\mathbf{1}_n) \times \tau_x, \psi_x\bigr)
  = \left(\frac{L^S(\tau, T)}{L^S(\tau^\vee, q^{-1} T^{-1})}\right)^n.
\]
Setting $\Delta(K^\bullet) = \prod_i \det(1 - T^{-1} \Fr^{-1} \mid H^i K^\bullet)^{(-1)^i}$, the Grothendieck--Lefschetz trace formula on $U$~\cite[Th\'eor\`eme~VI.1]{Laf02}—applied to each untwisted inducing system after factoring out $-T\Fr$ and invoking Poincar\'e duality, and then substituting $z_i T$—gives
\[
  \frac{L^S(\tau, T)}{L^S(\tau^\vee, q^{-1} T^{-1})}
  = e_U(\sigma_\tau)\, T^{-\chi_c(U_{\Fqb}, \sigma_\tau)}\, \frac{\Delta(K_o(\sigma_\tau))}{\Delta(K_c(\sigma_\tau))}.
\]
By localization, $\Delta(K_o(\sigma_\tau))/\Delta(K_c(\sigma_\tau)) = \Delta(P_S(\sigma_\tau))$. Raising this equality to the $n$-th power and recalling $N = -n\chi_c(U_{\Fqb}, \sigma_\tau)$ yields
\[
  \prod_{x \in S} \gamma_x\bigl(s, \pi_x(\mathbf{1}_n) \times \tau_x, \psi_x\bigr)
  = e_U(\sigma_\tau)^n\, T^N\, R_{\mathbf{1}_n}(T).
\]

Now pass from $\mathbf{1}_n$ to our general matrices $Y_x \in \SL_n(\cO_{L'})$ ($x \in S$). Because $\pi_x(Y_x)$ is the normalized induction of the $n$ unramified characters determined by the eigenvalues $\alpha_1, \dots, \alpha_n$ of $Y_x$ with $\prod_{i=1}^n \alpha_i = \det Y_x = 1$, writing each local epsilon factor first in its own variable $T^{\deg x}$ and replacing $T^{\deg x}$ by $\alpha_i T^{\deg x}$ scales the exact same monomial epsilon factor by the same power of each $\alpha_i$; since $\prod_{i=1}^n \alpha_i = 1$, the local epsilon factor $\varepsilon_x(s, \pi_x(Y_x) \times \tau_x, \psi_x)$ is unchanged upon replacing $\mathbf{1}_n$ by $Y_x$. On the other hand, for the ratio of local $L$-factors we have
\[
  \frac{L_S^\vee(Y, \tau, q^{-1} T^{-1})}{L_S(Y, \tau, T)}
  = \frac{\det(1 - T F_0 \mid \ker \partial)}{\det(1 - T^{-1} F_1^{-1} \mid \coker \partial)}
  = \det(-F_0 \mid \ker \partial)\, T^{\dim \ker \partial}\, R_Y(T).
\]
At each $x \in S$, the operator $F_0|_{\ker \partial}$ cyclically permutes $\deg x$ blocks with return map $Y_x \otimes \Fr_x$ on $\CC^n \otimes \sigma_\tau^{I_x}$. Consequently, $\dim \ker \partial$ is independent of $Y$, and the determinant of $F_0|_{\ker \partial}$ changes only by the factor $(\det Y_x)^{\dim \sigma_\tau^{I_x}} = 1$, hence is also independent of $Y$. Replacing $\mathbf{1}_n$ by $Y$ therefore multiplies $\prod_{x \in S} \gamma_x$ precisely by $R_Y(T) / R_{\mathbf{1}_n}(T)$, proving~\eqref{eq:reduced-test} and hence~\eqref{eq:char0-identity} in every test.

\medskip
\noindent\emph{Step 5: Descent modulo $\varpi$ and to $\cM_{k((t))}$.}
Because the field embedding $K_\tau \hookrightarrow \CC$ is injective on every coefficient of $T$, both the equality~\eqref{eq:char0-identity} and the vanishing of coefficients outside a finite exponent range hold over $K_\tau$, hence over $B_\tau$. Since there are only finitely many test rings $B_\tau$ and finitely many coordinates in~\eqref{eq:R-B-injections}, both sides of~\eqref{eq:char0-identity} vanish outside a single common finite exponent interval across all tests. By the injectivity of~\eqref{eq:R-B-injections}, identity~\eqref{eq:char0-identity} holds in $(\cM_{\cO} \otimes_H R)[T, T^{-1}]$.

Modulo $\varpi$, $D(-\widetilde{B})$ reduces to $D(-B) = D e_U(E \otimes \sigma)$ (as $K_c(E \otimes \sigma) \simeq G[-1]$). By Lemma~\ref{lem:eps-factor}, we therefore have $b \equiv 1 \pmod{\varpi}$. Reducing~\eqref{eq:char0-identity} modulo $\varpi$ yields
\[
  \overline{P}(T)\, \cJ(T) = \overline{P}'(q^{-1} T^{-1})\, \cJ^\vee(T)
  \qquad \text{in } \bigl(\cM_{\cO} \otimes_H (R/\varpi R)\bigr)[T, T^{-1}].
\]
By~\eqref{eq:unram-factorization}, Section~\ref{subsec:perfect-complexes}, and the reduction formulas at the end of Section~\ref{sec:lifting-boundary}, this equation is precisely the image of $\cU(T) = \cV(T)$ under the map $\cM_{k((t))} \to \cM_{\cO} \otimes_H (R/\varpi R)$.

Take the product of this equality over all local factors $R_\iota/\varpi R_\iota$ lying above our fixed maximal ideal $\fn \subset H/\varpi H$, and reduce modulo $\fn^j$ for an arbitrary integer $j \ge 1$. Since $R_0^\wedge / (\varpi, \fn^j) \simeq (H/(\varpi, \fn^j)) \otimes_k L'$, this shows that the image of $\cU(T) - \cV(T)$ vanishes in
\[
  \Bigl((\cM_{\cO}/\varpi \cM_{\cO}) \big/ \fn^j (\cM_{\cO}/\varpi \cM_{\cO})\Bigr) \otimes_k L'.
\]
Write any fixed degree-$d$ coefficient of $\cU(T) - \cV(T)$ inside $\cM_{k((t))} = (\cM_{\cO}/\varpi \cM_{\cO}) \otimes_k k((t))$ as a finite sum $\sum_i v_i \otimes a_i$, where $v_i \in \cM_{\cO}/\varpi \cM_{\cO}$ and the elements $a_i \in k((t))$ are linearly independent over $k$. Because $k((t)) \subset L'$, the elements $a_i$ remain linearly independent over $k$ inside $L'$. Consequently, $v_i \in \fn^j (\cM_{\cO}/\varpi \cM_{\cO})$ for every maximal ideal $\fn \subset H/\varpi H$ and every integer $j \ge 1$. Localizing at each maximal ideal $\fn$ and applying Krull's intersection theorem to the finitely generated $(H/\varpi H)$-module $\cM_{\cO}/\varpi \cM_{\cO}$ (Lemma~\ref{lem:integral-sep}) forces $v_i = 0$ for every $i$.

Thus $\cU(T) = \cV(T)$ coefficientwise in $\cM_{k((t))}$. Finally, because $\cU(T)$ has degrees bounded below and $\cV(T)$ has degrees bounded above (Section~\ref{sec:whittaker-sums}), their common series has only finitely many nonzero terms and therefore defines an equality of Laurent polynomials in $\cM_{k((t))}[T, T^{-1}]$.
\end{proof}

\section*{AI use declaration}
%======================================================================

OpenAI's ChatGPT was used to proofread the manuscript. The manuscript itself is written completely by the author, who takes full responsibility for the contents of the paper.

%======================================================================

\end{document}